\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[textwidth=6.45in,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr}
\definecolor{ink}{RGB}{22,63,83}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={CGI 79 — Nonlinear Echoes Force the One-Third Power in the Perturbation Bound for Velocity Decay near Kolmogorov Flow},pdfauthor={Rui Hao},pdfsubject={Nonlinear echoes and Sobolev perturbations in the two-dimensional Navier--Stokes equations}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\pdftrailerid{}
\begin{document}
\begin{center}
{\Large\bfseries CGI 79 --- Nonlinear Echoes Force the One-Third Power\\[3pt]
in the Perturbation Bound for Velocity Decay\\[3pt]
near Kolmogorov Flow\par}
\vspace{8pt}
{\large Rui Hao\par}
\vspace{4pt}
{\small This is the seventy-ninth paper in the series \emph{Complex Geometry of Integers}.\par}
\end{center}
\begin{abstract}
We construct smooth solutions of the unforced two-dimensional Navier--Stokes equations on each rectangular torus of aspect ratio $0<\kappa<1$. For every fixed finite $s\ge3$ and every $\beta<1/3$, the initial vorticity differs from $\sin y$ by $o(\nu^\beta)$ in $H^s$. Its horizontal average is exactly $\sin y$. On a prescribed time interval of diverging length, the nonzero horizontal modes of velocity exceed the scale
$(\nu^{1/3}+\langle t\rangle^{-1})\|P_{\ne}\Omega(0)\|_{H^s}$
by a factor tending uniformly to infinity. Thus no smaller power of viscosity can replace $1/3$ in the size assumption for this uniform velocity estimate. Two conjugate pairs of horizontal modes generate a finite sequence of echoes on regular arcs of the cosine. We compute the complex transfer coefficient and estimate the error for the full solution, including the generated mean flow. The velocity perturbation itself tends to zero uniformly on this interval.
\end{abstract}

\section{The velocity estimate and its range}\label{sec:intro}

Let $\mathbb T_l=\mathbb R/l\mathbb Z$, fix $0<\kappa<1$, and put
$\mathcal T=\mathbb T_{2\pi\kappa}\times\mathbb T_{2\pi}$.
On $\mathcal T$ consider
\begin{equation}\label{ns}
 \partial_t U-\nu\Delta U+U\cdot\nabla U+\nabla p=0,\qquad
 \nabla\cdot U=0,\qquad \int_{\mathcal T}U=0 .
\end{equation}
The viscosity satisfies $0<\nu<1$. Write
$\Omega=\partial_xU^y-\partial_yU^x$, $P_0$ for horizontal averaging,
$P_{\ne}=I-P_0$, and $\langle t\rangle=(1+t^2)^{1/2}$.
All spatial norms use normalized Haar measure. Sobolev norms use the Bessel weight on the physical frequencies. The exact solution
$e^{-\nu t}(b,0)$, $b(y)=\cos y$, has vorticity $e^{-\nu t}\sin y$.

Theorem 1.1 of Chen, Jia, Wei and Zhang \cite{CJWZ} states, in (1.3) and (1.5), that for sufficiently small $\nu$ and
$\|\Omega(0)-\sin y\|_{H^3}\le\epsilon_1\nu^{1/3}$ one has
\begin{equation}\label{contract}
 \|P_{\ne}U(t)\|_2
 \le C(\nu^{1/3}+\langle t\rangle^{-1})
 e^{-\epsilon\sqrt{\nu}\min(t,\nu^{-1})-\nu t}
 \|P_{\ne}\Omega(0)\|_{H^3},\qquad t\ge0 .
\end{equation}
Comment 3 following that theorem discusses the expected sharpness in Sobolev spaces. We address the necessary power of $\nu$ for the velocity conclusion. Define the ratio
\begin{equation}\label{ratio}
 \mathfrak R_s(t)=\frac{\|P_{\ne}U(t)\|_2}
 {(\nu^{1/3}+\langle t\rangle^{-1})\|P_{\ne}\Omega(0)\|_{H^s}} .
\end{equation}
We omit the exponential and allow $s$ derivatives on the right. Both changes make it harder to obtain a divergent ratio.

\begin{theorem}\label{thm:main}
For each real $3\le s<\infty$ and $\beta<1/3$ there are $\delta>0$,
$\alpha\in\kappa^{-1}\mathbb N$ and an integer $M\ge2$, all fixed independently of $\nu$, with the following property. Put
$N=\nu^{-1/3}$ and $\tau_1=N^{1-\delta}/\alpha-N^{20\delta}$.
For all sufficiently small $\nu$ there are smooth real initial data for \eqref{ns} with
\[
 P_0\Omega(0)=\sin y,\qquad
 \operatorname{supp}\mathcal F_x(P_{\ne}\Omega(0))
 \subset\{-M\alpha,-\alpha,\alpha,M\alpha\}
\]
such that the corresponding solutions satisfy
\begin{equation}\label{mainclaim}
 \|\Omega(0)-\sin y\|_{H^s}=o(\nu^\beta),\qquad
 \inf_{|t-\tau_1|\le N^{\delta/10}}\mathfrak R_s(t)
 \longrightarrow\infty\qquad(\nu\downarrow0).
\end{equation}
On this same interval $\|U(t)-e^{-\nu t}(b,0)\|_2$ tends uniformly to zero.
\end{theorem}

At $s=3$ this excludes \eqref{contract} on every ball of radius $c\nu^\beta$ with $\beta<1/3$ and $c>0$ independent of $\nu$. The data belong to the original class of flows. Restricting their initial horizontal average therefore suffices for the obstruction. The result leaves open changes of constants or logarithms at $1/3$, the powers for the separate vorticity bounds (1.4) and (1.6) of \cite{CJWZ}, and the behavior on Gevrey balls. It gives no departure of fixed size. We make no use of the forward stability theorem. Appendix~\ref{sec:aux} checks a separate issue with two auxiliary estimates in \cite{CJWZ}.

\subsection{Mechanism and proof}
Linear damping and enhanced dissipation for the Kolmogorov flow were studied by Wei, Zhang and Zhao \cite{WZZ}. Echoes in the Couette problem enter the nonlinear Euler construction of Deng and Masmoudi \cite{DM} and the linear analysis around a perturbed shear by Deng and Zillinger \cite{DZ}. In the present viscous problem the shear has turning points, and the velocity must be recovered after the last interaction. Three features of the construction are important.

First, we prescribe an outgoing low mode and an incoming high mode using wave operators on an odd subspace. Near $b=0$ the two inverse branches then contribute a single scalar resolvent coefficient. Its phase and its value at zero determine a nonvanishing terminal profile. Sections~\ref{sec:linear} and \ref{sec:scattering} prove the required linear estimates for the cosine, independently of Theorem 1.2 and Proposition 2.4 of \cite{CJWZ}.

Second, the low mode has already mixed for a time $T_0$ at initialization. This reduces the vertical velocity in the early transport estimate. Translating all the focusing times by the same amount preserves the phase at each interaction. Section~\ref{sec:early} starts the true solution directly from the two pairs of modes.

Third, a descending interaction can amplify vorticity by a factor of order $\eta H$, whereas a growing horizontal frequency suppresses the velocity response. Section~\ref{sec:late} uses this distinction to compare with a finite descending system. The horizontal mean is estimated along the actual evolution. Section~\ref{sec:focus} passes from a space-time estimate to a pointwise velocity profile on both sides of the prescribed focus. All limits in this argument keep the number of interactions fixed.

\section{Parameters and norms}\label{sec:setup}
For mean-zero vorticity let $u(f)=\nabla^\perp\Delta^{-1}f$, with
$\nabla^\perp=(-\partial_y,\partial_x)$ and the inverse zero on constants. Write
\[
 \omega=\Omega-e^{-\nu t}\sin y,\qquad W=u(\omega)=U-e^{-\nu t}(b,0).
\]
The exact perturbation equation is
\begin{equation}\label{pert}
 \mathcal L\omega=-W\cdot\nabla\omega,\qquad
 \mathcal L=\partial_t-\nu\Delta+e^{-\nu t}b\partial_x(1+\Delta^{-1}).
\end{equation}
We use vorticities odd in $y$ and horizontal frequencies $k=n\alpha$, $n\in\mathbb Z$, $\alpha=m_0/\kappa$. Choose the fixed integer $m_0$ sufficiently large for Section~\ref{sec:linear}. The velocity components are respectively even and odd in $y$. Transport, the heat equation and the multiplier in \eqref{pert} preserve this subspace. Existence, smoothness and uniqueness for smooth data follow from classical two-dimensional Navier--Stokes theory. In particular the imposed sublattice does not change the domain.

For $k\ne0$ set
\[
 \Delta_k=\partial_y^2-k^2,\quad H_k=1+\Delta_k^{-1},\quad
 u_k=(-\partial_y,ik)\Delta_k^{-1},\quad
 \mathcal U_k(t)=\exp(-ikt bH_k).
\]
Here and below a horizontal subscript denotes the coefficient of $e^{ikx}$, with $u_k f_k$ the corresponding velocity. The group preserves $\langle f,H_k f\rangle$ by symmetry of $b$ and $H_k$. Inner products are linear in the first argument. For time intervals understood from context let $\|\cdot\|_{p,q}$ denote $L^p_t L^q$ in that order and put
\begin{equation}\label{norms}
\begin{aligned}
 E_k(w)&=|k|^{1/2}\|w_k\|_{2,2}
          +|k|\||b'|^{1/2}w_k\|_{2,2},\qquad E_0=0,\\
 X_k(f)&=\|f_k\|_{\infty,2}+\sqrt{\nu}\|(\partial_y,k)f_k\|_{2,2}+E_k(u(f)).
\end{aligned}
\end{equation}
On a single mode we suppress the redundant Fourier projection.

Choose the scales in the following order, using exact terminating decimals.
\begin{equation}\label{parameters}
\begin{gathered}
 0<\delta<\min\{10^{-7}/s,(1-3\beta)/(100s)\},\qquad
 M=1+\left\lceil\frac{(s-1)(1-\delta)+0.001}{\delta}\right\rceil,\\
 H=N^{-1+2\delta},\qquad \eta=N^{1-\delta},\qquad
 T_0=N^{20\delta},\quad T=N^{0.55},\quad S_0=H\eta^{-s},\\
 k_j=j\alpha,\qquad \tau_j=\eta/k_j-T_0\quad (1\le j\le M),\\
 d_t=(1-e^{-\nu t})/\nu,\qquad \widetilde d_t=d_t+T_0,\qquad L_N=1+\log N .
\end{gathered}
\end{equation}
Our $T_0$ refers only to the phase translation. Define
\begin{equation}\label{weights}
\begin{gathered}
 a=\delta+\delta^2/(100s),\qquad b_1=8\delta,\qquad
 D=\lceil 2N^{0.005}\rceil+4,\qquad w_n=N^{a\min(|n|,D)},\\
 \mathcal M(f)=\sum_{n\in\mathbb Z}w_n
   [X_{n\alpha}(f)+N^{b_1}E_{n\alpha}(u(f))],\\
 S_w=N^{aM}S_0,\qquad R_*=N^{b_1}S_w,\qquad A_N=S_0(\eta H)^{M-1}.
\end{gathered}
\end{equation}
The weights are submultiplicative. Capping them makes the late norm finite on smooth solutions at fixed viscosity. If $\theta\in[0,1)$ is the ceiling excess in \eqref{parameters}, then
\begin{equation}\label{powers}
\begin{aligned}
 \eta H&=N^\delta,\qquad A_N=N^{-1.999+(3+\theta)\delta},\\
 S_w/A_N&=N^{a+(a-\delta)(M-1)},\quad
 (a-\delta)(M-1)<0.011\delta,\quad R_*\le N^{-1.9989}.
\end{aligned}
\end{equation}
Indeed $\delta(M-1)=(s-1)(1-\delta)+0.001+\theta\delta$.
For all sufficiently large $N$ we have $M<D$ and
$T<\tau_M<\cdots<\tau_1<N$. Constants may depend on the fixed construction, including $M$, unless uniformity is stated. Fixed powers of $L_N$ are absorbed only against strictly positive powers of $N$.
\section{A forced estimate on the odd subspace}\label{sec:linear}

The horizontal frequencies in the construction lie in a sublattice with
large spacing. This permits a direct estimate in the sine basis. The
two velocity norms require different weights near $b'=0$. We obtain
both from one positive commutator.

\begin{proposition}\label{prop:linear}
There is an absolute $\alpha_0$ such that for $\alpha\ge\alpha_0$,
$N\ge 2$, $\nu=N^{-3}$ and any interval $I=[r,r']\subset[0,N]$, an odd solution of
\[
 \mathcal L f=\operatorname{div}G+g_3+g_4,\qquad P_0g_3=0
\]
satisfies, for each $k\in\alpha\mathbb Z$,
\begin{equation}\label{lin:forced}
\begin{split}
 X_k(f)\le C L_N^4\big(&\|f_k(r)\|_2+\nu^{-1/2}\|G_k\|_{2,2}\\
 &+|k|^{-1/2}\|(\partial_y,k)g_{3,k}\|_{2,2}
 +\|g_{4,k}\|_{1,2}\big).
\end{split}
\end{equation}
At $k=0$ the $g_3$ term is omitted. All norms involving time are taken
on $I$. The constant is independent of $I,k,N$.
\end{proposition}

\subsection{Reduction and the Jacobi form}

We give the proof in steps. Project $G_1,g_3,g_4$ onto odd functions
of $y$ and $G_2$ onto even ones. This preserves the total source and
can only decrease the norms. The odd restriction to $(0,\pi)$ uses
measure $dy/\pi$, and $\partial_y G_2$ acts by integration by parts
against Dirichlet test functions. The zero mode follows by testing the
heat equation against $f_0$. Conjugation reduces the other modes to
$k>0$. We suppress the subscript $k$ on the inputs.

Within this section $n$ indexes the vertical coordinates.
Use the orthonormal basis $\sqrt{2}\sin(ny)$, $n\ge1$. Set
\[
 Q_n=(k^2+n^2)^{-1/2},\quad Q=\operatorname{diag}(Q_n),\quad
 F=H_k^{1/2} f,\quad J=H_k^{1/2} b H_k^{1/2}.
\]
Here $H_k=1-Q^2$ is uniformly positive. With $D_k=(\partial_y,k)$,
we have $\|D_k f\|_2=\|Q^{-1}f\|_2$ and
$\|u_k(f)\|_2=\|Qf\|_2$, where
$u_k(f)=(-\partial_y,ik)\Delta_k^{-1}f$. The evolution reads
\begin{equation}\label{lin:evolution}
 F_t+\nu Q^{-2}F+ik e^{-\nu t}JF
 =H_k^{1/2}(ikG_1+\partial_yG_2+g_3+g_4).
\end{equation}
Write $B_I$ for the sum in parentheses in \eqref{lin:forced} and
$U_I=\|F\|_{\infty,2}+\sqrt\nu\|Q^{-1}F\|_{2,2}$.
Self-adjointness of $J$ and the ordinary energy identity give
\begin{equation}\label{lin:ordinary}
 U_I^2\le C B_I\big(U_I+\sqrt{k}\|QF\|_{2,2}\big).
\end{equation}
Indeed the $g_3$ pairing is bounded pointwise by
$\|D_k g_3\|_2\|QF\|_2$, the divergence by
$\|G\|_2\|Q^{-1}F\|_2$ and the $g_4$ pairing by
$\|g_4\|_2\|F\|_2$. Take the supremum over the upper integration limit,
using $\|F(r)\|_2^2\le B_I U_I$.
For $k\ge N^2$,
\[
 \sqrt{k}\|QF\|_{2,2}+E_k(u(f))\le C\|f\|_{2,2}
 \le C k^{-1}\|D_k f\|_{2,2}\le C U_I.
\]
This proves the estimate in that range. Henceforth $\alpha\le k\le N^2$.

The sine product rule gives
\[
 (Jh)_n=t_n h_{n+1}+t_{n-1}h_{n-1},\qquad
 t_n=\tfrac12(1-Q_n^2)^{1/2}(1-Q_{n+1}^2)^{1/2}.
\]
We put $t_n=0$ for $n\le0$ and omit terms with missing indices.
Define $\delta_2 h_n=h_{n+2}-h_n$, $\gamma=N^{-8}$ and
$L=1-J^2+\gamma$. Fractional powers of $L$ use the positive
self-adjoint functional calculus. In this section $\|\cdot\|$ denotes
the sequence norm or its operator norm. Direct expansion yields
\begin{equation}\label{lin:form}
\begin{aligned}
 \langle Lh,h\rangle&=\sum_{n\ge1}d_n|\delta_2h_n|^2
                +\sum_{n\ge1}(p_n+\gamma)|h_n|^2,\\
 d_n&=t_nt_{n+1},\qquad
 p_n=1-t_n^2-t_{n-1}^2-d_n-d_{n-2}.
\end{aligned}
\end{equation}
For bounded shifts of the index, $Q_n$ changes by $O(Q_n^2)$.
Thus $d_n=1/4+O(Q_n^2)$ for $n\ge1$, and
$p_n=2Q_n^2+O(Q_n^3)$ for $n\ge3$. The two endpoint values are
$p_1=1/2+O(k^{-2})$ and $p_2=1/4+O(k^{-2})$.
In particular $L\ge cQ^2$ for sufficiently large $\alpha$.
Set $Y(h)=\|L^{1/2}Q^{1/2}h\|$. We will use
\begin{equation}\label{lin:Y}
\begin{split}
 Y(h)^2\asymp{}&\|Q^{1/2}\delta_2 h\|^2+\|Q^{3/2}h\|^2\\
 &+\gamma\|Q^{1/2}h\|^2+Q_1(|h_1|^2+|h_2|^2).
\end{split}
\end{equation}
In fact the potential in \eqref{lin:form} already controls
$\|Q^{3/2}h\|^2$, which pays for the error in commuting the difference
through $Q^{1/2}$ since $|\delta_2\sqrt{Q_n}|\le C Q_n^{3/2}$.

\subsection{A commutator with a positive potential}

Fix a smooth cutoff $0\le\chi\le1$ on the positive half-line, equal
to one on $[0,1]$ and zero on $[2,\infty)$. Put $R=N^{12}$ and
\[
 m(x)=\int_0^x (k^2+u^2)^{-1/2}\chi(u/R)\,du,\qquad
 m_n=m(n+1/2),\qquad \epsilon_n=m_{n+1}-m_n .
\]
Then $m_n\le C L_N$ and $|m^{(j)}(x)|\le C_j Q_n^j$ for
$j\ge1$ and $|x-n|\le2$, $x\ge0$. This uses $k\le N^2$ in the
transition region of $\chi$. Define the skew-adjoint matrix $B$ by
\[
 (Bh)_n=t_n m_n h_{n+1}-t_{n-1}m_{n-1} h_{n-1}.
\]
With $[B,J]=BJ-JB$, the entries two places off the diagonal equal
$-d_n\epsilon_n$ in positions $(n,n+2)$. Consequently
\begin{equation}\label{lin:comm-form}
\begin{aligned}
 \langle[B,J]h,h\rangle
 &=\sum_{n\ge1}d_n\epsilon_n|\delta_2h_n|^2
     +\sum_{n\ge1}r_n|h_n|^2,\\
 r_n&=2(t_n^2m_n-t_{n-1}^2m_{n-1})
             -d_n\epsilon_n-d_{n-2}\epsilon_{n-2}.
\end{aligned}
\end{equation}
At the endpoints $kr_1=1/2+O(k^{-2})$ and
$kr_2=1/4+O(k^{-2})$. For $n\ge3$, both $d_n$ and $d_{n-2}$
differ from $t_n^2$ by $O(Q_n^3)$. Subtract
$2(t_n^2-t_{n-1}^2)m_{n-1}$ from $r_n$. The remaining expression is
\[
 t_n^2(2\epsilon_{n-1}-\epsilon_n-\epsilon_{n-2})+O(Q_n^4)
 =-\tfrac14 m'''(n)+O(Q_n^4)
\]
by Taylor expansion at $n$. The retained coefficient is exactly
\[
 t_n^2-t_{n-1}^2=
 \frac{n(1-Q_n^2)}
 {(k^2+(n-1)^2)(k^2+(n+1)^2)}.
\]
For $3\le n\le R-2$ we have $m_{n-1}\ge(n-1/2)Q_n$ and
$-m'''(n)=(k^2-2n^2)Q_n^5$. Thus
\[
 r_n\ge\big[(2-C/k)n(n-1/2)+(k^2-2n^2)/4\big]Q_n^5-CQ_n^4
 \ge c Q_n^3.
\]
This is the point at which the variation of the Jacobi coefficients
contributes to positivity. Also $\epsilon_n\ge cQ_n$ for
$1\le n\le R-2$. For all $n\ge3$ we have
$|r_n|\le C L_N Q_n^3$ and $0\le\epsilon_n\le C Q_n$.
Beyond $R-2$ the omitted weighted differences cost at most
$C R^{-1}\|h\|^2$ and the potential error at most
$C L_N R^{-3}\|h\|^2$. By \eqref{lin:Y},
\[
 \langle[B,J]h,h\rangle\ge cY(h)^2-C(\gamma+R^{-1})\|h\|^2.
\]
Let $S=L^{-1/4}$ and $A=SBS$. Since $S$ commutes with $J$ and
$\|S\|\le\gamma^{-1/4}$, we conclude that
\begin{equation}\label{lin:positive}
 \langle[A,J]F,F\rangle\ge cY(SF)^2-CN^{-4}\|F\|^2.
\end{equation}

\subsection{Bounds for the multiplier in three norms}

We prove
\begin{equation}\label{lin:multiplier}
 \|A\|+\|Q^{-1}AQ\|+\|QAQ^{-1}\|\le C L_N^2.
\end{equation}

\paragraph{Second differences.}
Set $c_n=t_nm_n$ for $n\ge1$. Its forward differences of orders
$j=0,1,2$ satisfy $|\Delta_{\rm f}^j c_n|\le C L_N Q_n^j$,
where $\Delta_{\rm f} c_n=c_{n+1}-c_n$. This follows by differentiating
the defining smooth functions on $[1,\infty)$. For $n\ge2$,
\begin{equation}\label{lin:B-expansion}
 (Bh)_n=c_n\delta_2h_{n-1}+(c_n-c_{n-1})h_{n-1}.
\end{equation}
The first row is $c_1 h_2$ with $c_1=O(Q_1)$.
Equation \eqref{lin:form} gives
$\|Bh\|\le C L_N\|L^{1/2}h\|$. To gain one more difference, use
\begin{align*}
 \operatorname{Re}\langle Lh,Q^2h\rangle
 ={}&\|L^{1/2}Qh\|^2\\
 &-\sum_{n\ge1}d_n(Q_{n+2}-Q_n)^2
                    \operatorname{Re}(h_{n+2}\overline{h_n}).
\end{align*}
The sum has absolute value at most
$(1+C/k)\sum Q_n^4|h_n|^2$. Indeed $|Q_{n+2}-Q_n|\le 2 Q_n^2$,
$d_n\le1/4$, and shifting the weight back by two costs a factor
$1+O(1/k)$. The potential contributes at least
$(2-C/k)\sum Q_n^4|h_n|^2$ while leaving a fixed fraction of the
first two endpoint terms. Hence Cauchy--Schwarz, followed by the
product rule for $\delta_2(Qh)$, yields
\begin{equation}\label{lin:second}
 \|Q^2h\|+\|Q\delta_2 h\|+\sqrt\gamma\|Qh\|
 +Q_1(|h_1|+|h_2|)\le C\|Lh\|.
\end{equation}
For each $n\ge1$ we have
\[
 (Lh)_{n+2}=-d_{n+2}\delta_2^2 h_n+(d_n-d_{n+2})\delta_2 h_n
                         +(p_{n+2}+\gamma)h_{n+2}.
\]
Since $d_{n+2}\ge c$, $|d_n-d_{n+2}|\le C Q_n^3$,
$p_{n+2}\le C Q_n^2$ and $\gamma\|h\|\le\|Lh\|$, this proves
$\|\delta_2^2h\|\le C\|Lh\|$.

On applying $\delta_2$ to \eqref{lin:B-expansion} the three types of
terms are bounded, up to $C L_N$ and bounded index shifts, by
$|\delta_2^2 h_n|$, $Q_n|\delta_2 h_n|$ and $Q_n^2|h_n|$.
For $\delta_2(Bh)_1$ and $(Bh)_1,(Bh)_2$ use
$c_j=O(Q_1)$ for $j\le3$ and $h_{j+2}=h_j+\delta_2h_j$ for
$j=1,2$. Thus
\[
 \|QBh\|+\|\delta_2 Bh\|+|(Bh)_1|+|(Bh)_2|
 \le C L_N\|Lh\|.
\]
Also $\sqrt\gamma\|Bh\|\le C L_N\|Lh\|$. Inserting these bounds
in \eqref{lin:form} gives
$\|L^{1/2}Bh\|\le C L_N\|Lh\|$.
By skew-adjointness and complex interpolation we obtain
\begin{equation}\label{lin:interpolate}
 \|SBS\|+\|L^{-3/4}BL^{1/4}\|\le C L_N.
\end{equation}
Explicitly, interpolate at the midpoint between $BL^{-1/2}$ and
$L^{-1/2}B$, then between $L^{-1/2}B$ and $L^{-1}BL^{1/2}$.
The imaginary powers in each interpolation are unitary.

\paragraph{Commutation with vertical frequency.}
Let $Z=\operatorname{diag}(n)$. Commutators with $Z$ can be computed
by conjugating with $\exp(i\theta Z)$ and differentiating at zero.
For finite-band matrices the conjugated operators are norm smooth,
and this persists for the powers of $L$ used below since $\gamma>0$.
The identities hold first on finitely supported vectors and extend
by the indicated bounds.

For $n\ge2$, $([Z,J]h)_n=-t_n h_{n+1}+t_{n-1}h_{n-1}$. The first
row uses $h_2$, controlled by the endpoint potential. The same
difference argument as in \eqref{lin:B-expansion} yields
$\|[Z,J]h\|\le C\|L^{1/2}h\|$. Since $J$ commutes with $L$,
\[
 \|[Z,L]L^{-1/2}\|+\|L^{-1/2}[Z,L]\|\le C.
\]
Write $R_\lambda=(L+\lambda)^{-1}$.
The scalar integral for $x^{-1/4}$ and the spectral theorem give
\[
 {}[Z,S]=\frac{\sin(\pi/4)}{\pi}
 \int_0^\infty \lambda^{-1/4}R_\lambda[L,Z]R_\lambda\,d\lambda .
\]
Factoring $[L,Z]=L^{1/2}(L^{-1/2}[L,Z])$ gives
\begin{equation}\label{lin:ZS}
 \|[Z,S]L^{3/4}\|+\|L^{1/4}[Z,S]L^{1/2}\|\le C L_N .
\end{equation}
Indeed the integrands are bounded by
$C\lambda^{-1/4}(\gamma+\lambda)^{-3/4}$ for $0<\lambda\le1$
and $C\lambda^{-9/4}$ for $\lambda\ge1$ since $\|L\|\le2$.

The self-adjoint matrix $[Z,B]$ has entries $-c_n$ in positions
$(n,n+1)$ and $(n+1,n)$. Its norm is $O(L_N)$ both on $\ell^2$
and in $\|L^{1/2}\cdot\|$. For the latter bound the product rule
bounds the norm of $\delta_2([Z,B]h)$ by $C L_N$ times
$\|\delta_2h\|+\|Qh\|$, using $c_2=O(Q_1)$ in the first row. The first two output entries
are bounded by $C L_N(|h_1|+|h_2|+|\delta_2h_1|)$.
The $Q$ weight is comparable at adjacent indices, which handles the
remaining potential in \eqref{lin:form}. Duality and interpolation
therefore give $\|S[Z,B]L^{1/4}\|\le C L_N$. Combining with
\eqref{lin:interpolate} and \eqref{lin:ZS} in
\[
\begin{aligned}
 {}[Z,A]L^{1/2}
 &=([Z,S]L^{3/4})(L^{-3/4}BL^{1/4})+S[Z,B]L^{1/4}\\
 &\quad+(SBS)(L^{1/4}[Z,S]L^{1/2})
\end{aligned}
\]
bounds the left side by $C L_N^2$. Since $L\ge cQ^2$,
$\|QL^{-1/2}\|\le C$ and by duality
$\|L^{-1/2}h\|\le C\|Q^{-1}h\|$. It follows that
$\|ZAh\|\le C L_N^2\|Q^{-1}h\|$. Using $Q^{-2}=Z^2+k^2$
and $A^*=-A$ proves \eqref{lin:multiplier}.

\subsection{Recovering the two velocity norms}

We claim that for a diagonal multiplier $W$ satisfying
$|W_n|\le C\sqrt{Q_n}$ and $|\delta_2W_n|\le C Q_n^{3/2}$,
\begin{equation}\label{lin:transfer}
 \|L^{1/4}W L^{1/4}h\|\le C L_N Y(h).
\end{equation}
To prove this take $v=R_\lambda Lh$ for $\lambda>0$. We have
\begin{align*}
 \operatorname{Re}\langle (L+\lambda)v,Qv\rangle
 ={}&Y(v)^2+\lambda\|Q^{1/2}v\|^2\\
 &-\sum_{n\ge1}d_n(\sqrt{Q_{n+2}}-\sqrt{Q_n})^2
                         \operatorname{Re}(v_{n+2}\overline{v_n}).
\end{align*}
The derivative of $(k^2+x^2)^{-1/4}$ has magnitude at most
$\tfrac12(k^2+x^2)^{-3/4}$. Thus the absolute value of the sum
is at most $(1/4+C/k)\sum Q_n^3|v_n|^2$, absorbed by the potential
as in \eqref{lin:second}. On the other hand
$|\langle Lh,Qv\rangle|\le C Y(h)Y(v)$ by the polarized form
\eqref{lin:form}. In the difference term use
$\|Q^{-1/2}\delta_2(Qv)\|\le C(\|Q^{1/2}\delta_2 v\|
+\|Q^{3/2}v\|)$, and in the potential distribute $Q$ equally.
Consequently
\[
 Y(v)+\sqrt{\lambda+\gamma}\|Q^{1/2}v\|\le C Y(h).
\]
The multiplier conditions and \eqref{lin:Y} give
$\|L^{1/2}Wv\|\le C Y(v)$. Hence
\[
 \|L^{1/4}Wv\|\le\|Wv\|^{1/2}\|L^{1/2}Wv\|^{1/2}
 \le C(\lambda+\gamma)^{-1/4}Y(h).
\]

For large $\lambda$ we need an integrable improvement.
The matrix $Q^{1/2}LQ^{-1/2}$ has uniformly bounded entries and
fixed bandwidth. Also $\|Q^{1/2}Lh\|\le C Y(h)$ by writing
$(Lh)_n$ as the sum of two weighted differences from
\eqref{lin:form} and $(p_n+\gamma)h_n$.
For $\lambda$ exceeding twice the norm of this matrix, the Neumann
series for the conjugated equation yields
$\|Q^{1/2}v\|\le C\lambda^{-1}Y(h)$. In particular
$\|L^{1/4}Wv\|\le C\lambda^{-1}Y(h)$ there.
Integrating with
\[
 L^{1/4}h=\frac{\sin(\pi/4)}{\pi}
      \int_0^\infty\lambda^{-3/4}R_\lambda Lh\,d\lambda
\]
now proves \eqref{lin:transfer}. The integral over a bounded range
costs $O(1+|\log\gamma|)$.

Apply \eqref{lin:transfer} with $h=SF$. The operator monotonicity of
the square root gives $Q\le C L^{1/2}$ from $Q^2\le C L$. Taking
$W=Q^{1/2}$ yields
\begin{equation}\label{lin:unweighted}
 \|QF\|=\|Q^{1/2}WF\|\le C\|L^{1/4}WF\|\le C L_N Y(SF).
\end{equation}
For the other norm, let $V$ synthesize a sequence in either the
normalized sine basis or the normalized cosine system with the
constant omitted. The product formulas for multiplication by $\sin y$
give
\[
 \|\sin y\, Vh\|_2^2
 \le C\big(\|\delta_2h\|^2+|h_1|^2+|h_2|^2\big)
 \le C\langle Lh,h\rangle.
\]
For example the interior coefficients are half differences of
entries two places apart, and the missing indices contribute only
the first two entries. On $(0,\pi)$ the multiplier $\sin y$ is
positive. Since $VV^*$ is an orthogonal projection,
$(V^*\sin y\,V)^2\le V^*(\sin^2 y)V\le C L$.
The square root inequality therefore implies
$\|\sqrt{\sin y}\,Vh\|_2\le C\|L^{1/4}h\|$ for either synthesis map.
The two components of $\sqrt{k}\,u_k(f)$ are synthesized, up to
constant factors of modulus one, from $WF$ with respective entries
\[
 W_n=\sqrt{k}\,n Q_n^2(1-Q_n^2)^{-1/2},\qquad
 W_n=k^{3/2}Q_n^2(1-Q_n^2)^{-1/2}.
\]
Both meet the hypotheses of \eqref{lin:transfer} by differentiation
and $kQ_n,nQ_n\le1$. Combining the bounds and using
$\|Qf\|\le C\|QF\|$ gives
\begin{equation}\label{lin:velocity}
 \|u_k(f)\|_2+\sqrt{k}\,\||b'|^{1/2}u_k(f)\|_2
 \le C L_N Y(SF).
\end{equation}

\subsection{The integrated commutator identity}

Set $W_I=\sqrt{k}\,\|Y(SF)\|_{L^2(I)}$. By \eqref{lin:ordinary}
and \eqref{lin:unweighted},
\begin{equation}\label{lin:first-energy}
 U_I^2\le C L_N B_I (U_I+W_I).
\end{equation}
Take the time derivative of the real quantity $\langle iAF,F\rangle$
in \eqref{lin:evolution}. The transport term gives exactly
$k e^{-\nu t}\langle[A,J]F,F\rangle$.
By \eqref{lin:positive} its integral is at least
$c W_I^2-CkN^{-4}|I|\,U_I^2$, since $e^{-\nu t}\ge1/2$.
Here $kN^{-4}|I|\le N^{-1}$. The endpoint terms are
$O(L_N^2 U_I^2)$ by \eqref{lin:multiplier}. The absolute value of the
integrated viscosity contribution is bounded by
\[
 2\nu\|Q^{-1}F\|_{2,2}\|Q^{-1}AF\|_{2,2}
 \le C L_N^2 U_I^2.
\]
The divergence and the $g_4$ term cost at most $C L_N^2 B_I U_I$,
using $\|Q^{-1}AF\|\le C L_N^2\|Q^{-1}F\|$ and the ordinary
operator bound. The $g_3$ pairing costs at most
\[
 2\|D_k g_3\|_{2,2}\|QAF\|_{2,2}
 \le C L_N^2 \|D_k g_3\|_{2,2}\|QF\|_{2,2}
 \le C L_N^3 B_I W_I .
\]
It follows that
\[
 W_I^2\le C L_N^2\big[U_I^2+B_I(U_I+L_N W_I)\big].
\]
Substitute \eqref{lin:first-energy} on the right and add the two
inequalities to obtain $U_I+W_I\le C L_N^3 B_I$.
Equation \eqref{lin:velocity} then proves \eqref{lin:forced}.

The energy calculations hold first for smooth periodic data of the
specified parity. Smooth approximations converge in the source norms
in \eqref{lin:forced}, and the estimate applied to differences gives
the energy solution on $I$. Uniqueness follows from the ordinary
energy identity. This completes the proof of
Proposition~\ref{prop:linear}.
\section{Scattering and the transfer between modes}\label{sec:scattering}

The construction uses free profiles on two arcs about the zeros of $b$.
At each step the stream function integrated through one focus determines
the free profile for the next step. We compute this integral, including
its phase. Oddness reduces the two evaluations at a regular level to one
scalar.

\subsection{Profiles prescribed at one end of time}
For $|k|\ge\alpha>1$ let
\[
 (f,g)_{H_k}=\langle f,H_k g\rangle,\qquad
 \mathcal U_k(t)=\exp(-ikt bH_k),\qquad H_k=1+\Delta_k^{-1}.
\]
Here the inner product is linear in the first argument.
The bounds $1-\alpha^{-2}\le H_k\le 1$ hold in the sense of forms.
Since $H_k bH_k$ is self-adjoint, $\mathcal U_k$ is unitary for
$(\,\cdot\,,\,\cdot\,)_{H_k}$. For integers $m\ge0$,
\begin{equation}\label{wav:growth}
 \|\mathcal U_k(t)f\|_{H^m}
 \le C_{k,m}\langle t\rangle^m\|f\|_{H^m}.
\end{equation}
Indeed, $\partial_y$ commutes with $H_k$, and the equation for the
$m$th derivative has a source bounded in $L^2$ by
$C_m |k| \|\mathcal U_k(t)f\|_{H^{m-1}}$ for $m\ge1$.
Integration and induction prove \eqref{wav:growth} for both signs of time.

\begin{proposition}\label{prop:wave}
On the odd subspace the limits
\begin{equation}\label{wav:wave}
 \mathcal W_k^\pm Q
 =\lim_{t\to\pm\infty}\mathcal U_k(-t)e^{-iktb}Q
\end{equation}
exist strongly in $L^2$. They define isometries from ordinary $L^2$
into $L^2$ with inner product $(\,\cdot\,,\,\cdot\,)_{H_k}$.
Let $Q$ be smooth, odd and supported in a fixed compact subset of
$\{b'\ne0\}$. Then $\phi=\mathcal W_k^\pm Q$ is smooth, and for
$\pm t\ge1$,
\begin{align}
 \|e^{iktb}\mathcal U_k(t)\phi-Q\|_{H^m}
 &\le C\langle t\rangle^{-1}, \label{wav:vort}\\
 \|e^{iktb}\Delta_k^{-1}\mathcal U_k(t)\phi\|_{H^m}
 &\le C\langle t\rangle^{-2}. \label{wav:stream}
\end{align}
Off the support of $Q$ both fields decay faster than any power in
every fixed $C^m$ norm. Each bound, including that for $\|\phi\|_{H^m}$,
uses only a fixed finite Sobolev norm of $Q$ and depends linearly on
that norm. In particular,
\begin{equation}\label{wav:h8}
 \|\mathcal W_k^\pm Q\|_{H^1}\le C_k\|Q\|_{H^8}.
\end{equation}
The constants in the expansion may depend on $k$, the order of differentiation and the fixed compact set.
\end{proposition}

\begin{proof}
For a positive integer $L$ set
\[
 w^{(L)}=e^{-iktb}\sum_{r=0}^{L}t^{-r}A_r,\qquad
 \psi^{(L)}=e^{-iktb}\sum_{r=2}^{L+2}t^{-r}D_r .
\]
Start with $A_0=Q$ and $D_0=D_1=0$. Successively solve
\begin{align*}
 -k^2(b')^2D_{r+2}-ik(2b'\partial_y+b'')D_{r+1}+\Delta_k D_r
 &=A_r &&(0\le r\le L),\\
 (r+1)A_{r+1}&=ikbD_{r+2} &&(0\le r<L).
\end{align*}
Division takes place on a neighborhood of the support. All coefficients
remain odd and smooth with support in $\operatorname{supp}Q$.
After removal of $e^{-iktb}$, the residuals
$\Delta_k\psi^{(L)}-w^{(L)}$ and
$(\partial_t+ikb)w^{(L)}+ikb\psi^{(L)}$ have orders
$O(|t|^{-L-1})$ and $O(|t|^{-L-2})$, respectively, in every fixed
Sobolev norm. Restoring the phase and applying $\Delta_k^{-1}$ to
the first residual gives
\[
 \|(\partial_t+ikbH_k)w^{(L)}(t)\|_{H^m}
 \le C_{k,m,L,Q}|t|^{m-L-1}\qquad (|t|\ge1).
\]
For $L>2m$, \eqref{wav:growth} gives an integrable derivative of
$\mathcal U_k(-t)w^{(L)}(t)$ in $H^m$. Its limit agrees in $L^2$
with \eqref{wav:wave} by the uniform $L^2$ group bound.
Integrating the residual against $\mathcal U_k(t-r)$ from the
appropriate end of time to $t$ yields
\[
 \|\mathcal U_k(t)\phi-w^{(L)}(t)\|_{H^m}
 \le C_{k,m,L,Q}|t|^{2m-L}.
\]
The elliptic residual gives the same error bound for the stream
function relative to $\psi^{(L)}$. Removing the phase costs at most
$C_{k,m}\langle t\rangle^m$. Taking $L$ arbitrarily large and using
Sobolev embedding proves the claimed expansions and localization.
For \eqref{wav:h8} take $m=1$ and $L=4$. The coefficient $D_{r+2}$
uses at most $r$ derivatives of $Q$. Even $\partial_y\Delta_k D_6$
uses at most seven. Thus the residual is bounded by
$C_k|t|^{-4}\|Q\|_{H^8}$ in $H^1$, and integration back to $|t|=1$
followed by propagation to zero proves \eqref{wav:h8}.

Finally $\Delta_k^{-1}e^{-iktb}Q\to0$ in $L^2$, by nonstationary
phase against smooth tests and compactness of $\Delta_k^{-1}$.
Consequently the $H_k$ energy of $e^{-iktb}Q$ tends to $\|Q\|_2^2$.
Unitarity gives the isometry. The smooth profiles avoiding the
critical points are dense in odd $L^2$, so uniform boundedness in
\eqref{wav:wave} gives the asserted strong limits on that space.
\end{proof}

For later use, if $\phi^N$ denotes the vertical Fourier truncation of
$\phi$ to $|l|\le N^{1/4}$, then for fixed $k,m$ and any $B>0$,
\begin{equation}\label{wav:cut}
 \sup_{|t|\le2N}\|e^{iktb}\mathcal U_k(t)(\phi-\phi^N)\|_{H^m}
 \le C_{k,m,B,Q}N^{-B}.
\end{equation}
In fact \eqref{wav:growth} and the phase together cost $O_{k,m}(N^{2m})$,
whereas $\|\phi-\phi^N\|_{H^m}\le N^{-r/4}\|\phi\|_{H^{m+r}}$
for every positive integer $r$. This also works without the phase
and with $\Delta_k^{-1}$ inserted immediately before the group.

\subsection{Resolvent boundary values on a common band}

We work with $k\ge\alpha$ in the rest of this section. For real
$c$ near zero put $y_c=\arccos c$ and
\begin{align}
 D_k^0&=\Delta_k+1,\qquad
 C_k(c)=D_k^0+c\,\operatorname{pv}(b-c)^{-1},\nonumber\\
 \zeta_c&=\frac{\delta_{y_c}-\delta_{-y_c}}{|b'(y_c)|},
 \qquad h_k(c)=[C_k(c)^{-1}\zeta_c](y_c). \label{wav:diag}
\end{align}
All distributions, Green functions and form pairings in the resolvent
calculation use ordinary $dy$. In particular $\delta_a$ acts by
evaluation with no $2\pi$ factor. We take the principal value using
the variable $b-c$ near the two roots.

\begin{lemma}\label{wav:band}
There is a $c_0>0$ depending only on $\alpha$ such that on
$|c|\le c_0$ the real function $h_k$ is smooth and
\begin{equation}\label{wav:hbound}
 -h_k(c)\asymp_\alpha k^{-1},\qquad
 |h_k'(c)|\le C_\alpha k^{-1},\qquad
 h_k(0)=-\frac{\tanh(\pi\sqrt{k^2-1}/2)}{2\sqrt{k^2-1}}.
\end{equation}
For $z=c\pm i\rho$, $\rho>0$, the multiplication operators
$M_z=(b-z)^{-1}$ extend continuously in $H^1\to H^{-1}$ norm to
the respective real boundaries with values
\begin{equation}\label{wav:pv}
 M_\pm(c)=\operatorname{pv}(b-c)^{-1}\pm i\pi\delta(b-c).
\end{equation}
On the odd subspace $D_k^0+zM_z$ has a bounded inverse from
$H^{-1}$ to $H^1$ up to each boundary for $0\le\rho\le c_0$.
\end{lemma}

\begin{proof}
Localize near each root and change variables to $v=b(y)$. Pairing the
multiplier against $f,g\in H^1$ gives integrals of $F(v)/(v-z)$,
where the cutoff, the Jacobian and the two factors give
$\|F\|_{H^1(\mathbb R)}\lesssim\|f\|_{H^1}\|g\|_{H^1}$ by the
one-dimensional product estimate. Off these neighborhoods the kernel
is smooth. With $\widehat F(\xi)=\int e^{-iv\xi}F(v)\,dv$, on the
upper side the integral equals
$i\int_0^\infty e^{iz\xi}\widehat F(\xi)\,d\xi$, and on the lower
side it equals $-i\int_{-\infty}^0 e^{iz\xi}\widehat F(\xi)\,d\xi$.
Cauchy--Schwarz with weight $1+\xi^2$ and dominated convergence
give continuity in operator norm on each closed side. Splitting
the kernel into $(v-c)/((v-c)^2+\rho^2)$ and
$\pm i\rho/((v-c)^2+\rho^2)$ gives \eqref{wav:pv} first on smooth
tests by subtraction of $F(c)$ near the pole, then by density.

Write $\mathcal E_k(f)^2=\int (|f'|^2+k^2|f|^2)\,dy$.
The form of $-D_k^0$ dominates
$(1-\alpha^{-2})\mathcal E_k(f)^2$. The multiplier bound is uniform
in this stronger norm. Choosing $c_0$ small makes the inverse
Neumann series converge uniformly in the indicated region and gives
$-C_k(c)\asymp_\alpha \mathcal E_k^2$ as forms.
In the dual norm $\|\zeta_c\|_{\mathcal E_k'}\asymp_\alpha k^{-1/2}$.
The upper bound follows by point evaluation and
$\sum_{l\in\mathbb Z}(l^2+k^2)^{-1}\lesssim k^{-1}$.
For the lower bound use a smooth bump of unit height and width
$\varepsilon_0/k$ at $y_c$ with its odd reflection at $-y_c$,
where $\varepsilon_0$ is a small absolute constant. Its
$\mathcal E_k$ norm is $O(\sqrt{k})$. By oddness,
\[
 -h_k(c)=\frac{|b'(y_c)|}{2}\,
 \langle\zeta_c,(-C_k(c))^{-1}\zeta_c\rangle_{dy}.
\]
This proves the two-sided size estimate.

For smooth dependence choose a smooth cutoff $\xi_0$ equal to one
near zero and supported in $(-1/2,1/2)$. On $(0,\pi)$ use
$Y_c(r)=\arccos(b(r)+c\,\xi_0(b(r)))$ and extend it oddly.
After decreasing $c_0$, this is a smooth family of diffeomorphisms
equal to the identity near the endpoints. Pull back the forms
and functionals by $y=Y_c(r)$. The second-order and mass terms
acquire coefficients $1/Y_c'$ and $Y_c'$, respectively. Near
the roots the singular term is a fixed $\operatorname{pv}(1/b(r))$
times a smooth Jacobian, and the point evaluations in $\zeta_c$
are fixed with smooth coefficients. Away from the roots the
remaining coefficients are smooth. Thus the transformed forms
are smooth in operator norm from $\mathcal E_k$ to $\mathcal E_k'$
with uniformly bounded first derivative. The transformed functional
and its first derivative have norms $O_\alpha(k^{-1/2})$.
Differentiating the inverse of the transformed form and the preceding
pairing proves smoothness and the bound for $h_k'$. This argument
differentiates coefficients with fixed evaluation points.

At $c=0$, the odd periodic inverse reduces to the Dirichlet inverse
on $(0,\pi)$. With $\lambda=\sqrt{k^2-1}$ its kernel at $(y,r)$ is
\[
 -\frac{\sinh(\lambda\min(y,r))\sinh(\lambda(\pi-\max(y,r)))}
 {\lambda\sinh(\pi\lambda)}.
\]
It vanishes at the endpoints and has derivative jump one.
Evaluation at $y=r=\pi/2$ gives \eqref{wav:hbound}.
\end{proof}

\subsection{From incoming data to the full time integral}

\begin{proposition}\label{prop:transfer}
Let $Q$ be smooth and odd with compact support in $|b|<c_0$, and
let $\phi=\mathcal W_k^-Q$. Then $\phi=\mathcal W_k^+q_+$, where
\begin{equation}\label{wav:out}
 q_+=\frac{1-i\pi b h_k(b)}{1+i\pi b h_k(b)}Q .
\end{equation}
The integral
\begin{equation}\label{wav:transfer}
 \mathcal T_k\phi
 =\int_{\mathbb R} e^{iktb}\Delta_k^{-1}\mathcal U_k(t)\phi\,dt
 =\frac{2\pi}{k}\frac{h_k(b)}{1+i\pi b h_k(b)}Q
\end{equation}
converges absolutely in every fixed $C^m$ norm. Products with $Q$
in these formulas extend by zero outside the band.
\end{proposition}

\begin{proof}
Start with an arbitrary smooth odd $\phi$. For either sign,
\[
 e^{iktb}\mathcal U_k(t)\phi\rightharpoonup
 q_\pm=(\mathcal W_k^\pm)^*\phi\qquad (t\to\pm\infty)
\]
in ordinary $L^2$, where the adjoint takes the $H_k$ inner product
on the range side. Indeed, only the odd part of a test function contributes. Testing with smooth odd $F$ supported away
from $b'=0$, one can replace the pairing against $e^{-iktb}F$
by the $H_k$ pairing at a cost bounded by
$C_\alpha\|\phi\|_2\|\Delta_k^{-1}e^{-iktb}F\|_2=o(1)$.
Now use unitarity, \eqref{wav:wave} and density.

Take the average of $e^{\pm iktb}\mathcal U_k(\pm t)\phi$ on
$t>0$ against $\epsilon e^{-\epsilon t}\,dt$. This has weak limit
$q_\pm$ as $\epsilon\downarrow0$, by boundedness and the preceding
weak convergence. Integration by parts in $t$ gives its value at $y$
as
\begin{equation}\label{wav:abel}
 \phi(y)\mp ikc\Psi_\pm(c,y),\qquad c=b(y),\qquad
 \Psi_\pm(c)=\Delta_k^{-1}
 [\epsilon\pm ik(bH_k-c)]^{-1}\phi.
\end{equation}
Indeed the derivative of the integrand before weighting is
$\mp ikb e^{\pm iktb}\Delta_k^{-1}\mathcal U_k(\pm t)\phi$.
For fixed $\epsilon>0$ all evaluations follow from
\eqref{wav:growth} and exponential integrability. Setting
$z=c\pm i\epsilon/k$ gives the exact identity
\[
 (D_k^0+zM_z)\Psi_\pm(c)=(\pm ik)^{-1}M_z\phi,
\]
since $(b-z)\Delta_k+b=(b-z)(D_k^0+zM_z)$.
In particular the coefficient in this resolvent is $z$,
while the prefactor in \eqref{wav:abel} is $c$.

By Lemma~\ref{wav:band} the limits of $\Psi_\pm(c)$ in $H^1$ are
uniform on $|c|\le c_0$. Thus one may pass to the limit before
evaluating at $y_c$, and \eqref{wav:abel} identifies continuous
representatives on the upper half circle,
\[
 q_\pm(y_c)
 =[(D_k^0+cM_\pm(c))^{-1}D_k^0\phi](y_c).
\]
For odd $g$, $\delta(b-c)g=g(y_c)\zeta_c$. Applying $C_k(c)^{-1}$
to the limiting equation and evaluating gives
\[
 q_\pm(y_c)=
 \frac{[C_k(c)^{-1}D_k^0\phi](y_c)}{1\pm i\pi c h_k(c)}.
\]
Odd reflection gives the values on the other arc.

Now specialize to $\phi=\mathcal W_k^-Q$. The isometry implies
$q_-=Q$. The last quotient gives \eqref{wav:out} in the band,
and its phase factor has modulus one. Thus the $L^2$ norm of $q_+$
on the band alone equals $\|Q\|_2=\|\phi\|_{H_k}$, where
$\|\phi\|_{H_k}^2=(\phi,\phi)_{H_k}$. Since the adjoint is a contraction,
$q_+$ vanishes off the band. Also
$\|\phi-\mathcal W_k^+q_+\|_{H_k}^2
=\|\phi\|_{H_k}^2-\|q_+\|_2^2=0$.
The outgoing profile is smooth by Lemma~\ref{wav:band}.
We can therefore apply \eqref{wav:vort}--\eqref{wav:stream}
at both ends. They imply absolute convergence in \eqref{wav:transfer}.
Integrating the derivative of $e^{iktb}\mathcal U_k(t)\phi$
gives $ikb\,\mathcal T_k\phi=Q-q_+$. Substitution proves
\eqref{wav:transfer} away from the zeros of $b$, and continuity
fixes its values at the zeros as well.
\end{proof}

\subsection{A quantitative bound for the terminal profile}

Choose once and for all a smooth real odd $P$ supported compactly
in $|b|<c_0$ and equal to one in a neighborhood of $\pi/2$.
Both the band and the cutoff can be fixed independently of $M$.
With $k_j=j\alpha$, define the ideal profiles by
\begin{align}
 Q_M&=P,\qquad \phi_j=\mathcal W_{k_j}^- Q_j,\qquad
 Z_j(t)=\mathcal U_{k_j}(t-\tau_j)\phi_j , \nonumber\\
 Q_{j-1}&=\alpha b'P\,\mathcal T_{k_j}\phi_j
 =\frac{2\pi}{j}b'P\frac{h_{k_j}(b)}{1+i\pi b h_{k_j}(b)}Q_j
 \qquad (M\ge j\ge2). \label{wav:chain}
\end{align}
The factors $b'P$ are even. The profiles $Q_j$ stay odd, smooth and
supported in the same band. Propositions~\ref{prop:wave}
and~\ref{prop:transfer} give, for fixed $M$ and all $t$,
\[
 \|u_{k_j} Z_j(t)\|_2\lesssim_M\langle t-\tau_j\rangle^{-1},
 \qquad \|Z_j(t)\|_{H^2}\lesssim_M\langle t-\tau_j\rangle^2,
 \qquad u_k=(-\partial_y,ik)\Delta_k^{-1}.
\]
The first estimate follows by differentiating the stream function
with the phase restored. The transfer at each step is multiplication
by a scalar function. A single test at the last step controls the
physical velocity while retaining the phase of the product.

\begin{proposition}\label{prop:quant}
For every $M\ge2$ and $z\in\mathbb R$,
\begin{equation}\label{wav:ideal}
 \|u_\alpha\mathcal U_\alpha(z)\phi_1\|_2
 \gtrsim_\alpha
 \frac{M^{-17/2}}{\langle z\rangle}
 \frac{(\pi/\alpha)^{M-1}}{(M!)^2}.
\end{equation}
The implicit constant allows the fixed cutoffs. This bound concerns
the ideal profiles. Error estimates comparing them with the viscous
solution may depend on $M$.
\end{proposition}

\begin{proof}
Near $c=0$, on the arc where $P(y_c)=1$,
\[
 Q_1(y_c)=\prod_{j=2}^M m_j(c),\qquad
 m_j(c)=\frac{2\pi}{j}
 \frac{b'(y_c)h_{k_j}(c)}{1+i\pi c h_{k_j}(c)}.
\]
By \eqref{wav:hbound} the logarithmic derivatives $m_j'/m_j$
are bounded uniformly in $j$. Set $\lambda_j=\sqrt{(j\alpha)^2-1}$.
The two negative factors $b'(\pi/2)$ and $h_{k_j}(0)$ give
\begin{align*}
 C_M^0:=Q_1(\pi/2)
 &=\prod_{j=2}^M \frac{\pi}{j\lambda_j}\tanh(\pi\lambda_j/2)\\
 &=\frac{(\pi/\alpha)^{M-1}}{(M!)^2}
 \prod_{j=2}^M
 \frac{\tanh(\pi\lambda_j/2)}{\sqrt{1-(j\alpha)^{-2}}}
 \asymp_\alpha\frac{(\pi/\alpha)^{M-1}}{(M!)^2}.
\end{align*}
The absolute logarithms of the correction factors are bounded by
$C_\alpha(j^{-2}+e^{-c_\alpha j})$. In particular $C_M^0>0$.
The quotient $Q_1(y_c)/C_M^0$ is the exponential of the integral
from $0$ to $c$ of $\sum_{j=2}^M m_j'/m_j$. Its distance from one
is at most $e^{C_\alpha M|c|}-1$. For a sufficiently small fixed
$d>0$, independent of $M$, this proves
$\operatorname{Re}Q_1(y_c)\ge C_M^0/2$ throughout $|c|\le d/M$.

Choose $0\le\chi\in C_c^\infty((-d,d))$ nonzero and set
$F_M(y)=\chi(Mb(y))$ on $(0,\pi)$ with odd extension.
Changing variables on its support gives
\[
 \operatorname{Re}\langle Q_1,F_M\rangle\gtrsim C_M^0/M,
 \qquad \|F_M\|_{H^8}\lesssim M^{15/2}.
\]
The first bound adds the two arcs with the same sign.
By isometry and unitarity,
\[
 \langle Q_1,F_M\rangle=
 \langle \mathcal U_\alpha(z)\phi_1,
 H_\alpha\mathcal U_\alpha(z)\mathcal W_\alpha^-F_M\rangle.
\]
With normalized Haar measure the dual of
$\|(\partial_y,\alpha)g\|_2$ is exactly $\|u_\alpha f\|_2$,
by the Fourier symbol $(l^2+\alpha^2)^{-1/2}$.
The second factor in this pairing has
$\|(\partial_y,\alpha)\,\cdot\,\|_2$ norm at most
$C_\alpha\langle z\rangle M^{15/2}$ by
\eqref{wav:growth} and \eqref{wav:h8}. This proves \eqref{wav:ideal}.
\end{proof}
\section{Initial data and the early evolution}\label{sec:early}

\subsection{Four horizontal modes}
Use $P,\phi_M$ from \eqref{wav:chain}, put $p=\mathcal W_{-\alpha}^+P$, and truncate $p,\phi_M$ as in \eqref{wav:cut}. This projection allows analytic estimates without assuming analytic scattering data. Define $L,F$ by the indicated modes and their complex conjugates at the opposite frequencies, with all other modes zero.
\begin{equation}\label{initial}
\begin{aligned}
 G_0(t,y)&=\exp\left(-\nu\alpha^2(b'(y))^2\int_0^t\widetilde d_r^2\,dr\right),\\
 L_{-\alpha}(t)&=H G_0(t)\mathcal U_{-\alpha}(\widetilde d_t)p^N,\\
 F_{k_M}(t)&=S_0\mathcal U_{k_M}(t-\tau_M)\phi_M^N,\\
 \Omega(0)&=\sin y+L(0)+F(0),\qquad U(0)=u(\Omega(0)).
\end{aligned}
\end{equation}
Here $p$ denotes a profile only in this construction. The data are real and smooth with $P_0 U(0)=(b,0)$. By \eqref{wav:growth} and interpolation between successive integer orders,
\begin{equation}\label{size}
 \|\Omega(0)-\sin y\|_{H^s}
 \lesssim_M HT_0^s+S_0\eta^s
 \lesssim_M N^{-1+(2+20s)\delta}=o(\nu^\beta).
\end{equation}
Let $g=\omega-L$, $v=u(L)$ and $q=t+T_0$. In particular $g(0)=F(0)$.

\subsection{Bounds for the low mode}
For $0\le t\le\tau_1$, $\widetilde d_t\asymp q$, $\nu q^3\lesssim1$ and every fixed positive order spatial derivative of $G_0$ is $O(\nu q^3)$.
We claim
\begin{equation}\label{low}
\begin{aligned}
 \|L\|_\infty+q^{-1}\|\nabla L\|_\infty&\lesssim H,\\
 |v^x|&\lesssim H(|b'|/q+q^{-2}),\qquad |v^y|\lesssim Hq^{-2},\\
 \|\mathcal L L\|_2&\lesssim\nu Hq,\qquad
 \|v\cdot\nabla L\|_2\lesssim H^2/q .
\end{aligned}
\end{equation}
Indeed for $\ell=-\alpha$ put $\Phi=\Delta_\ell^{-1}\mathcal U_\ell(\widetilde d_t)p^N$.
Proposition~\ref{prop:wave} gives $\|\Phi\|_\infty\lesssim q^{-2}$ and
$|\Phi'|\lesssim |b'|/q+q^{-2}$. We have
\[
 \Delta_\ell^{-1}(G_0\Delta_\ell\Phi)
 =G_0\Phi-\Delta_\ell^{-1}
 [2\partial_y(G_0'\Phi)-G_0''\Phi].
\]
The last term is $O(\nu q)$ in $W^{1,\infty}$ since the fixed periodic Green kernel and its first derivative are integrable and its second derivative is a finite measure. Thus it is $O(q^{-2})$ there. The first two lines of \eqref{low} follow. In $\mathcal L L$ the inviscid terms cancel up to this commutator, since $d_t'=e^{-\nu t}$. The derivative of $G_0$ cancels the term from two derivatives on the oscillatory phase. All remaining diffusion terms cost $O(\nu H q)$ by \eqref{wav:vort}. The transport bound follows componentwise.

\begin{proposition}\label{prop:early}
At the deterministic time $T=N^{0.55}$ the actual solution satisfies
\begin{equation}\label{entry}
 \sum_n w_n\|(g-F)_{n\alpha}(T)\|_2\lesssim_M N^{-6\delta}S_w .
\end{equation}
On $[0,T]$ the weight $A$ defined below satisfies
$\|Ag\|_{\infty,2}+\sqrt\nu\|\nabla Ag\|_{2,2}\lesssim_M S_w$.
\end{proposition}

\subsection{Decreasing radii}
Put $d=g-F$ and $w=v+u(g)$. Then
\begin{equation}\label{deq}
 \mathcal Ld+w\cdot\nabla d
 =-\mathcal L L-v\cdot\nabla L-\mathcal L F
   -w\cdot\nabla F-u(g)\cdot\nabla L=:\mathcal B,\qquad d(0)=0 .
\end{equation}
For a fixed sufficiently large $C_1$ define Fourier weights on $(n\alpha,j)$ by
\begin{align*}
 \mu(t)&=a\log N+2-C_1N^{-0.85}t,&
 \lambda(t)&=\eta^{-1}(1+\sqrt{T_0/q}),\\
 A_x&=e^{\mu|n|},&
 A&=e^{\mu|n|+\lambda|j|}.
\end{align*}
For large $N$, $\mu-a\log N\ge1$. Use the norms, restricted to any prefix of $[0,T]$,
\[
 Y(f)=\|Af\|_{\infty,2}+\sqrt\nu\|\nabla Af\|_{2,2},\qquad
 Z(f)=\left(\sum_{|n|\le J_e}X_{n\alpha}(A_x f;[t_e,T])^2\right)^{1/2},
\]
where $t_e=N^{0.4}$, $J_e=N^{0.25}$, and the interval in $Z$ is intersected with the prefix, giving zero before $t_e$. We first derive a priori estimates, then justify the weights by approximation.

Here $\|A\widehat f\|_1$ denotes an absolute sum over both Fourier indices. Splitting at physical radius $N^4$, Cauchy--Schwarz on the lattice gives
\begin{equation}\label{split}
 \|A\widehat{u(f)}\|_1
 \lesssim \sqrt{L_N}\|Af\|_2+N^{-4}\|\nabla Af\|_2 .
\end{equation}
The two squared kernel sums are bounded by $C L_N$ and $C N^{-8}$. For a single horizontal mode, summing $(k^2+j^2)^{-1}$ over vertical indices with the origin deleted gives the bound $C\|(Af)_k\|_2$ for the velocity sum on that mode.

The explicit modes obey
\begin{equation}\label{earlyfields}
\begin{aligned}
 Y(F)+Z(F)+\eta^{-1}\|A\partial_y F\|_{\infty,2}
             +\|A\partial_x F\|_{\infty,2}&\lesssim_M S_w,\\
 \|A\widehat v^x\|_1&\lesssim N^a H q^{-1/2},\\
 \|A\widehat v^y\|_1&\lesssim N^a H q^{-3/2}.
\end{aligned}
\end{equation}
To verify these bounds, a fixed vertical exponential weight $e^{c|j|}$ gives growth at most $e^{C_k|t|}$ for $\mathcal U_k(t)$ by its bounded generator in that space. Initial projections cost at most $e^{c N^{1/4}}$ times a constant. The Gaussian and its derivatives are bounded on a fixed complex strip. Thus for $L,v$ and their fixed derivatives and products the tail $|j|>N^{0.8}$ is exponentially small even with the weight $e^{\lambda |j|}$. For $F$ the same argument works above $C_M'\eta$ with $C_M'$ sufficiently large. This also applies to the explicit linear residuals by their equations. Below these cutoffs the vertical weight is bounded uniformly in $N$. Since $|t-\tau_M|\asymp_M\eta$ on $[0,T]$, the incoming estimates \eqref{wav:vort}--\eqref{wav:stream} give $\|u(F)\|_2\lesssim_M S_0/\eta$, and $\sqrt{\nu T}\eta\lesssim1$. Finally the one-dimensional inequality
$\|\widehat h\|_1\lesssim\|h\|_2^{1/2}\|h\|_{H^1}^{1/2}$ follows by splitting the series. Apply it to each component of $v$ using \eqref{low},
$\partial_yv^y=-\partial_xv^x$ and $\partial_yv^x=\partial_xv^y-L$.

\subsection{The five source bounds}
Assume $Y(d)+Z(d)\le S_w$, so that $Y(g)+Z(g)\lesssim_M S_w$.
The following rows bound $\|A(\cdot)\|_{1,2}$ on the prefix. Constants may depend on $M$.
\begin{equation}\label{erows}
\begin{aligned}
 \mathcal L L,\ v\cdot\nabla L\quad &\lesssim N^{2a}(H/N+H^2 L_N),\\
 \mathcal L F\quad &\lesssim \nu T(\eta^2+T)S_w,\\
 v\cdot\nabla F\quad &\lesssim N^aH(\sqrt T+\eta/\sqrt{T_0})S_w,\\
 u(g)\cdot\nabla F\quad &\lesssim
 \eta(T\sqrt{L_N}+N^{-4}\sqrt{T/\nu})S_w^2,\\
 u(g)\cdot\nabla L\quad &\lesssim N^a H S_w
 \big[(t_e+T_0)^2+T+T^{3/2}\\
 &\hspace{30mm}{}+J_e^{-1}T^2+\eta^{-1}(T^2+T^3)\big].
\end{aligned}
\end{equation}
The first row follows by integration of \eqref{low} and the tail bound. For the second, the coefficient error in the inviscid equation for $F$ is $O_M(\nu t)$, and two derivatives cost $O_M(\eta^2)$. The third and fourth use the absolute velocity sums in \eqref{earlyfields} and \eqref{split}, submultiplicativity and Young's convolution inequality. In particular $\int_0^T q^{-3/2}\,dt\le2/\sqrt{T_0}$.

For the last row shift by either of the two horizontal indices of $L$, paying at most $e^\mu\lesssim N^a$. Commute the vertical weight onto the velocity. At vertical input $j$ and shift $l$ the error in the weight is at most $\lambda|l|e^{\lambda(|l|+|j|)}$. The one-mode velocity sum after \eqref{split}, convolved with $|l|e^{\lambda|l|}\widehat{\nabla L}(l)$ in $\ell^2_l$, costs $C\lambda H q^2\|Ag\|_2$ before the horizontal factor. For the principal term use the physical $L^\infty$ bounds $CH$ and $CHq$ for the two derivatives. Up to $t_e$ use the energy bound. Thereafter
\[
 \|A u(g)^y\|_{L^2([t_e,T];L^2)}
 \lesssim Z(g)+(J_e^{-1}+\sup\lambda)\sqrt{T}\,Y(g).
\]
Indeed the nonzero low horizontal indices with weight $A_x$ are covered by $E_k$, the mean vertical velocity vanishes, and the high indices gain $J_e^{-1}$ by inversion. Replacing $A_x$ by $A$ costs at most $\lambda |j|$ relative to $A$, canceled by the velocity multiplier. Pairing with $q$ in time proves the last row of \eqref{erows}.
After division by $S_w$ the five bounds are at most a constant times, respectively,
\[
 N^{-0.0009},\quad N^{-0.45},\quad N^{-7\delta},\quad
 N^{-0.4},\quad N^{-0.14}.
\]
Here the slow coefficient $N^aH\eta/\sqrt{T_0}$ equals
$N^{-8\delta+\delta^2/(100s)}$.

\subsection{Energy and observation}\label{early:energy}
Test the weighted equation with $K_0Ad$, where $K_0=I+P_{\ne}\Delta^{-1}$ is positive definite with a uniform lower bound. The unweighted linear transport is skew in this inner product. Multiplication by $b$ shifts the vertical frequency by one, so the weight commutator costs at most
$C\lambda\sum |n||\widehat{Ad}|^2$, absorbed by $-\mu'$.
For transport by $w$, at physical frequencies $p'+q'=h$ incompressibility gives
\[
 |\widehat w(p')\cdot q'|
 \le\Big(\sum_i|\widehat w^i(p')q'_i|\Big)^{1/2}
     \Big(\sum_i|\widehat w^i(p')h_i|\Big)^{1/2}.
\]
With $p'$ fixed, apply Cauchy--Schwarz to the input and output, using the same sum of component weights on each. Submultiplicativity then bounds the energy term by
\[
 C\sum_{i=x,y}\|A\widehat w^i\|_1
     \sum_{q'}|q'_i|\,|\widehat{Ad}(q')|^2 .
\]
The two terms from $v$ in \eqref{earlyfields} can be absorbed by $-\mu'$ and
$-\lambda'=\frac12\eta^{-1}\sqrt{T_0}q^{-3/2}\gtrsim N^{-1.825+11\delta}$.
In particular, the vertical estimate in \eqref{earlyfields} gives the pointwise ratio
\[
 \frac{\|A\widehat{v^y}\|_1}{-\lambda'}
 \lesssim_M \frac{N^a H\eta}{\sqrt{T_0}}
 = N^{-8\delta+\delta^2/(100s)}=o(1).
\]
For $u(g)$ the first term of \eqref{split} is smaller than either derivative cost. The integrated second term is at most
\[
 C N^{-4}\|Ad\|_{\infty,2}\|\nabla Ag\|_{2,2}\|\nabla Ad\|_{2,2}
 \lesssim_M N^{-1}S_wY(d)^2.
\]
Integration against the remaining source in \eqref{erows} yields
$Y(d)\lesssim_M N^{-7\delta}S_w$.

Starting at $t_e$, apply Proposition~\ref{prop:linear} to $A_xd$ for $|n|\le J_e$, and sum in $\ell^2_n$. The initial value and $\mathcal B$ contribute $O_M(N^{-7\delta}S_w)$ before $C L_N^4$. The three additional terms, in order from the horizontal weight derivative, transport by $v$ and transport by $u(g)$, cost at most
\begin{align*}
 &C N^{-0.85}J_eT\,Y(d),\\
 &C N^aH(J_e L_N+N^{3/2}t_e^{-3/2})Y(d),\\
 &C_M N^{3/2}(\sqrt{TL_N}+N^{-4}\nu^{-1/2})S_wY(d).
\end{align*}
For the second row use the horizontal output cutoff on $\partial_x(v^x d)$ as an $L^1_tL^2$ source. Use $\partial_y(v^y d)$ in divergence form with $\|v^y\|_{2,\infty}\lesssim Ht_e^{-3/2}$. The third row uses divergence form and \eqref{split}. The coefficients are $O_M(N^{-0.05})$ before the logarithmic loss. Consequently
\[
 Y(d)+Z(d)\lesssim_M N^{-6\delta}S_w .
\]
This strictly improves the bootstrap. For each horizontal cutoff in Section~\ref{early:approx}, first run the estimate up to $t_e$ with $Z=0$. At $t_e$ the time integrals in $Z$ vanish. The remaining initial value satisfies $Z(d;t_e)\lesssim Y(d;[0,t_e])$ since $A_x\le A$. This absorbs the jump at $t_e$, after which both norms vary continuously with the upper endpoint. The bound $\mu-a\log N\ge1$ and Cauchy--Schwarz give \eqref{entry}.

\subsection{Justification of the approximation}\label{early:approx}
Project only the horizontal output of the nonlinearity to $|n|\le K$ with $K>2M+2$. The explicit fields lie in the projection. For fixed $K,\nu$ the one-mode absolute velocity bound following \eqref{split} and the finite horizontal sum give a locally Lipschitz product into weighted $L^2$ on a fixed analytic radius. In divergence form the full vertical heat kernel costs at most $C(\nu t)^{-1/2}$, locally integrable. Thus the integral equation starts and restarts at the current radii, which decrease. The linear terms are bounded there for fixed cutoff. 
To justify the dissipation norm before starting the bootstrap, let $\omega^K$ be the projected perturbation and $B_K=\sup_t\|A\omega^K(t)\|_2$ on a local interval of existence. Put $A_\varepsilon=A_x e^{(\lambda-\varepsilon)|j|}$, with $0<\varepsilon<\min_{[0,T]}\lambda$. The same product bound gives
$\|A_\varepsilon(u(\omega^K)\omega^K)\|_2\le C_K B_K^2$.
At this smaller radius the Fourier sums can be differentiated. Keeping the favorable sign of the radius derivatives and applying Young's inequality to the divergence term gives
\[
 \frac{d}{dt}\|A_\varepsilon\omega^K\|_2^2+
 \nu\|\nabla A_\varepsilon\omega^K\|_2^2
 \le C_{K,\nu}(B_K^2+B_K^4).
\]
Integration and monotone convergence as $\varepsilon\downarrow0$ give finite local dissipation at the full radius. The integrable majorants in Section~\ref{early:energy} now justify passing to that radius in the weighted energy estimate for $d$. Its two stages give bounds independent of $K$, so the projected solutions extend to $T$.

At fixed $\nu,N$ these approximations are bounded in $L^\infty_tL^2\cap L^2_t H^1$. The equation bounds their time derivatives in $L^2_t H^{-1}$ by the two-dimensional Sobolev product bound (or use the uniform positive radii). Compactness in $L^2_tL^2$ and weak continuity of each Fourier coefficient identify the limit with the unique smooth solution, including at $T$. Lower semicontinuity, first for finite sums and then for the full norms, proves Proposition~\ref{prop:early}.
\section{A directional estimate for the reaction term}\label{sec:late}

Work on $I=[T,\tau_1]$ or any initial subinterval of $I$. Write
$\mathcal P^\nu_k(t,\sigma)$ for the homogeneous propagator of $\mathcal L_k$,
and $\mathcal S_k$ for its solution operator with zero initial data. Time norms without
further qualification are on the interval under consideration. Fix a smooth
even cutoff $\chi_0$ equal to one in a neighborhood of the support of $P$,
with support in $\{|b'|\ge c_*\}$ for some $c_*>0$. We use the following consequence of
the construction in Section~\ref{sec:early}. For $\ell=\pm\alpha$,
\begin{equation}\label{late:envelope}
 \|e^{i\ell\widetilde d_t b}L_\ell(t)\|_{C^2}\lesssim H,
 \qquad
 \|(1-\chi_0)L_\ell(t)\|_{C^1}\lesssim_A H N^{-A}
 \quad (A>0).
\end{equation}
Indeed $\widetilde d_t\gtrsim T$ on $I$, the dephased coefficients of the
outgoing expansion are supported on the regular band of the free profile,
and the Gaussian has uniformly bounded derivatives since $\nu\eta^3\le 1$.
The truncation errors are smaller than every fixed inverse power of $N$.

Let $m\in\alpha\mathbb Z\setminus\{0\}$, $r=|m|\le N$, $k=m+\ell$.
For a divergence-free velocity mode $w_m$ with $w_m^x$ even and $w_m^y$ odd,
define
\[
 \mathcal R_{m,\ell}(w)
 = \mathcal S_k\big[\widetilde d_t b'\, w_m^y\,i\ell\chi_0 L_\ell\big].
\]
This is the response to the derivative of the phase in $-w_m^y\partial_y
L_\ell$, localized on the regular arcs.

\begin{lemma}\label{late:direction}
For all allowed outputs, including $k=0$, we have
\begin{equation}\label{late:any}
 X_k(\mathcal R_{m,\ell}(w))
 \lesssim L_N^8 r^{-2/3}\eta H E_m(w).
\end{equation}
If $m\ell>0$ and $r\le N^{0.005}$, then
\begin{equation}\label{late:up}
 E_k\big(u(\mathcal R_{m,\ell}(u(f)))\big)
 \lesssim L_N^8 N^{0.995}H X_m(f).
\end{equation}
Both estimates hold with an arbitrary measurable time restriction on the
source, keeping the full observation interval.
\end{lemma}

\begin{proof}
Partition $I$ into $\lceil r^{2/3}\rceil$ intervals of length
$D_s\lesssim\eta r^{-2/3}$. First restrict the input to one interval $B$.
On one monotonicity arc use $c=b(y)$ and write the source as
$e^{-i\ell\widetilde d_t b}a_t(c)$. Extend $a_t$ by zero in $c$. With
$B_0=\eta H E_m(w;B)$ we have
\begin{equation}\label{late:amp}
 r\|a\|_{L^2(B\times\mathbb R)}
 +\|\partial_c a\|_{L^2(B\times\mathbb R)}\lesssim B_0.
\end{equation}
On the support of the cutoff the Jacobian and its inverse are bounded.
The velocity derivative satisfies $\partial_y w_m^y=-imw_m^x$, and
$r\||b'|^{1/2} w_m\|_{2,2}$ controls both terms after
\eqref{late:envelope}. Smooth cutoffs used to separate arcs cost a fixed
constant.

On this arc alone let $z$ solve the scalar transport equation
$(\partial_t+ik e^{-\nu t}b)z=e^{-i\ell\widetilde d_t b}a_t(b)$ with zero
data at the start of $B$. All time norms of this scalar solution and its derivatives are taken on $B$. After $B$ we propagate the endpoint of the full response. Extend the response by zero to the rest of the circle.
The other arc carries its odd reflection. With the Fourier transform in $c$ using the sign
$-i\xi c$, the transform of $e^{ikd_t b}z$ is bounded in modulus by
\[
 B_*(\xi)=\int_B|\widehat a_\sigma(\xi-md_\sigma+\ell T_0)|\,d\sigma .
\]
Since $d'_\sigma$ is bounded above and below by positive constants,
\[
 \sup_\xi\int_B
 \left\langle(\xi-md_\sigma+\ell T_0)/r\right\rangle^{-2}\,d\sigma
 \lesssim 1.
\]
Cauchy--Schwarz with this weight, followed by Plancherel and
\eqref{late:amp}, gives
$\|B_*\|_2\lesssim\|a\|_{2,2}+r^{-1}\|\partial_c a\|_{2,2}
\lesssim B_0/r$. In particular $\|z\|_{\infty,2}\lesssim B_0/r$.

For $k\ne0$, test against $\psi$ with
$\|(\partial_y,k)\psi\|_2=1$. In the $c$ variable the test function is
$h=(\widetilde\chi\psi/|b'|)\circ y(c)$, with a slightly larger cutoff
equal to one on the original arc support. Then
$\|h\|_2+|k|^{-1}\|h'\|_2\lesssim |k|^{-1}$. Taking the supremum over
$\psi$ in the Fourier pairing gives
\[
 |k|\|u_k(z)(t)\|_2
 \lesssim\big\|\langle\xi/|k|\rangle^{-1}
                   B_*(\xi+kd_t)\big\|_{L^2_\xi}.
\]
Integrating the square first in time after shifting $\xi$ yields
\begin{equation}\label{late:scalar}
 |k|\|u_k(z)\|_{2,2}\lesssim \|B_*\|_2\lesssim B_0/r .
\end{equation}
Here and below $u_k(h)=(-\partial_y,ik)\Delta_k^{-1}h$. For $k=0$ the
observation is absent.

For the gradient estimate, the coefficient of $b$ in the Duhamel phase
is $\ell\widetilde d_t+m(d_t-d_\sigma)$. Rewrite
$d_t-d_\sigma=\int_\sigma^t d'_v\,dv$. Interchanging the integrals gives
the contribution of the second term to $\partial_y z$ as
\[
 -im b'\int_{\inf B}^t d'_v e^{-ik(d_t-d_v)b}z(v)\,dv .
\]
The derivative on $a$ is estimated directly using \eqref{late:amp}. Thus
\[
 \sqrt\nu\|(\partial_y,k)z\|_{2,2}
 \lesssim \sqrt{\nu D_s}\,(\eta+rD_s+|k|) B_0/r
                    +\sqrt\nu D_s B_0
 \lesssim B_0/r .
\]
Indeed $\nu\eta^3\le1$, $r\le N$ and
$\sqrt\nu D_s\lesssim N^{-1/2}r^{-2/3}\le r^{-1}$.

Recombine the reflected arcs, so that $z$ and the total source are odd.
On $B$ the difference between the true response and $z$ has source
$\nu\Delta_k z-ik e^{-\nu t}b\Delta_k^{-1}z$. Use the divergence part of
Proposition~\ref{prop:linear} for the first term. For the second use its
$g_3$ bound and
\[
 |k|^{-1/2}\|(\partial_y,k)(ik e^{-\nu t}b\Delta_k^{-1}z)\|_{2,2}
 \lesssim |k|\|u_k(z)\|_{2,2}\qquad (k\ne0).
\]
This term vanishes for $k=0$. The response on $B$ costs
$C L_N^4 B_0/r$ in $X_k$. Continue the true endpoint data homogeneously
after $B$, paying an additional $C L_N^4$. Summing these separate
responses by Cauchy--Schwarz over the time intervals costs at most
$C r^{1/3}$, proving \eqref{late:any}. If the input ends by $N^{0.995}$,
the factor $\eta$ in $B_0$ can be replaced by $C N^{0.995}$ because it
only bounds $\widetilde d_t$ at input times. This proves the early part
of \eqref{late:up}.

For the remaining input in \eqref{late:up} set $w_m=u_m(f_m)$ and
$B_f=X_m(f)$. Denote the source amplitude after removing
$e^{-i\ell\widetilde d_\sigma b}$ by $a_\sigma(y)$, now in the original
variable and including both arcs. Let $\mathcal R$ denote the response
to this late part. Use the approximation
\begin{align*}
 \xi_{t,\sigma}&=k(d_t-d_\sigma)+\ell\widetilde d_\sigma,\\
 G_{t,\sigma}&=\exp\left(-\nu(b')^2
                          \int_\sigma^t\xi_{v,\sigma}^2\,dv\right),\\
 z(t)&=\int_{\sigma\le t}e^{-i\xi_{t,\sigma}b}G_{t,\sigma}a_\sigma
                  \,d\sigma ,
\end{align*}
where the input is restricted to $\sigma\ge N^{0.995}$. Since $k,\ell$
have the same sign, $|\xi_{t,\sigma}|\gtrsim t$ throughout this integral.
On the regular support every fixed-order derivative of $G_{t,\sigma}$
is bounded, by absorption of powers of the exponent. Write
$D_i=\sup_t\int_{\sigma\le t}\|G_{t,\sigma}a_\sigma\|_{H^i}\,d\sigma$.
The estimates
\[
 \|w_m^y\|_{L^2_t H^1_y}\lesssim r^{1/2} B_f,\qquad
 \|w_m^y\|_{L^\infty_t H^2_y}\lesssim r B_f
\]
follow respectively from divergence and the multiplier $im\Delta_m^{-1}$.
Together with \eqref{late:envelope}, they give
\[
 D_1\lesssim N^{3/2} r^{1/2}H B_f\lesssim N^{1.515}H B_f,
 \qquad
 D_2\lesssim N^2 r H B_f\lesssim N^{2.025}H B_f .
\]

Split the vertical frequencies at $K=N^{0.7}$. On the low frequencies
test against $\|(\partial_y,k)\psi\|_2=1$ as before,
now with $\|\partial_y^2\psi\|_2\le K$. Integrating by parts twice
against $e^{-i\xi_{t,\sigma}b}$ costs bounded factors from $1/b'$ and
its derivatives. The product rule and Cauchy--Schwarz bound the resulting
pairing by $C N^{-1.99}(D_2+K D_1)$. On the high frequencies the velocity
multiplier is bounded by $K^{-1}$. Therefore
\begin{align}
 \mathcal E:=|k|\|u_k(z)\|_{2,2}
 &\lesssim N^{0.005+1/2-1.99}(D_2+K D_1)
                 +N^{-0.195}\|z\|_{\infty,2}\notag\\
 &\lesssim N^{0.73}H B_f+N^{-0.195}\|z\|_{\infty,2}.
 \label{late:E}
\end{align}
The time derivative of $G_{t,\sigma}$ cancels the term containing
$\nu \xi_{t,\sigma}^2(b')^2$ from the Laplacian. More explicitly, writing
$A=G_{t,\sigma}a_\sigma$ and $\xi=\xi_{t,\sigma}$, the remaining local
integrand of $\mathcal L_k z$ after subtraction of the input is
\[
 -\nu\partial_y(e^{-i\xi b}\partial_y A)
 +\nu e^{-i\xi b}
   (i\xi b'\partial_y A+i\xi b'' A+k^2 A).
\]
Estimate the first term as a divergence and the second in $L^1_tL^2_y$,
using $|\xi|+k^2\lesssim 1+|k|N$. The nonlocal contribution costs
$C\mathcal E$ before the logarithmic factor, as in \eqref{late:scalar}.
Proposition~\ref{prop:linear} gives
\begin{align*}
 X_k(\mathcal R-z)
 &\lesssim L_N^4\left[(\sqrt{\nu N}+\nu N(1+|k|N))D_1+\mathcal E\right]\\
 &\lesssim L_N^4(N^{0.53}H B_f+\mathcal E).
\end{align*}
By \eqref{late:any},
$\|\mathcal R\|_{\infty,2}\lesssim L_N^8 N H B_f$.
Use $\|z\|_{\infty,2}\le\|\mathcal R\|_{\infty,2}+X_k(\mathcal R-z)$
in \eqref{late:E}. Absorb the term $C L_N^4 N^{-0.195}\mathcal E$.
This bounds $E_k(u(\mathcal R))$ by
$C L_N^{12}N^{0.81}H B_f$, which suffices for \eqref{late:up}.
\end{proof}

\section{Comparison with the descending system}\label{late:comparison}

In this section write $u=u(g)$ and $a_g=P_0u^x$. The equation for the
remainder is exactly
\begin{align}
 \mathcal L g={}&-\mathcal L L-v\cdot\nabla L
 -(P_{\ne}u)\cdot\nabla L-a_g\partial_x L
 -v\cdot\nabla g-u\cdot\nabla g .\label{late:rem}
\end{align}
On a prefix of $[T,\tau_1]$ assume
\begin{equation}\label{late:boot}
 R=\mathcal M(g)\le C_0R_*.
\end{equation}
All bounds below hold uniformly in its endpoint. Constants in estimates
using \eqref{late:boot} may depend on $C_0$.

\subsection{The evolving horizontal mean}\label{late:mean}

The horizontal component of the averaged momentum equation gives
\[
 (\partial_t-\nu\partial_y^2)a_g
   =-\partial_y P_0[(v^x+u^x)(v^y+u^y)],\qquad a_g(0)=0.
\]
The base velocity has no vertical component, and the horizontal mean of
the vertical velocity vanishes. Write $a_g=a_{vv}+a_c$ by solving the
heat equation from time zero for the pure $v^xv^y$ product and for all
remaining products, respectively.

Recall $q=t+T_0$. The bounds in Section~\ref{sec:early} give
$\|v^x\|_\infty\lesssim H/q$ and $\|v^y\|_\infty\lesssim H/q^2$.
Use $\partial_y v^y=-\partial_x v^x$,
$\partial_y v^x=\partial_x v^y-L$ and $\|\partial_y L\|_\infty\lesssim Hq$.
All horizontal derivatives here cost fixed constants. The product rule
gives $\|\partial_y^i(v^x v^y)\|_\infty\lesssim H^2 q^{i-3}$ for $i=1,2$.
Heat contraction and time integration yield
\begin{equation}\label{late:vv}
 \|a_{vv}\|_{\infty,\infty}\lesssim H^2/T_0=N^{-2-16\delta},
 \qquad
 \|a_{vv}\|_{L^\infty_t H^1_y}\lesssim H^2\log(2N).
\end{equation}

For the other products only opposite nonzero modes can contribute.
On $[0,T]$ the analytic bound of Section~\ref{sec:early}, with horizontal
radius at least one, gives
\[
 \sup_{t\le T}\sum_{m\ne0}
 \big(\|u_m(t)\|_\infty+\|\nabla u_m(t)\|_2\big)\lesssim_M S_w.
\]
This uses Cauchy--Schwarz in the horizontal sum, the Biot--Savart bound
and one-dimensional Sobolev embedding. On the late prefix,
$\|\nabla u_m\|_{\infty,2}\lesssim X_m(g)$ and, for $m\ne0$,
\begin{equation}\label{late:interpolate}
 \|u_m\|_{2,\infty}
 \lesssim\|u_m\|_{2,2}^{1/2}\|u_m\|_{L^2_t H^1_y}^{1/2}
 \lesssim \eta^{1/4}|m|^{-1/4}X_m(g).
\end{equation}
Here the first factor uses the unweighted observation in $E_m$.
For $v$ one has $\|\nabla v\|_{\infty,2}\lesssim H$ and
$\|v\|_{2,\infty}\lesssim H$ by explicit decay. Differentiate each product
once and integrate its $L^2_y$ norm in time, using Cauchy--Schwarz on
the late prefix. This gives
\[
 \|a_c\|_{\infty,2}\lesssim_{M,C_0}
 T(H+S_w)S_w+\eta^{3/4}(H+R_*)R_*
 \lesssim_{M,C_0} N^{-2.248}.
\]
The exact identity $-\partial_y a_g=P_0g$, the zero spatial mean, and
\eqref{late:vv} give
$\|a_c\|_{L^\infty_t H^1_y}\lesssim_{M,C_0} N^{-1.998}$.
Interpolation in $y$ gives
$\|a_c\|_{\infty,\infty}\lesssim_{M,C_0} N^{-2.123}$. In particular
\begin{equation}\label{late:meanbound}
 \|a_g\|_{\infty,\infty}\lesssim_{M,C_0} N^{-2-16\delta}.
\end{equation}
This estimate includes the entire history before $T$.

\subsection{Downward transitions and homogeneous propagation}

Define $\mathcal D f$ by summing $\mathcal R_{m,\ell}(u(f))$ at each
output $k=m+\ell$, over $0<|m|\le N$ and $m\ell<0$. This includes the
transition to zero. For $r<N^{0.005}$ the weight ratio of output to
input is $N^{-a}$, since the horizontal weight is uncapped there.
Elsewhere the ratio is at most $N^a$ and $r^{-2/3}\le N^{-0.01/3}$.
The estimate \eqref{late:any}, applied also to the velocity part of the
output with the same weight $N^{b_1}$ on the input velocity, gives
\begin{equation}\label{late:down}
 \mathcal M(\mathcal D f)
 \lesssim L_N^8(N^{\delta-a}+N^{\delta+a-0.01/3})\mathcal M(f)
 =o(1)\mathcal M(f).
\end{equation}
Indeed $\eta H=N^\delta$ and the number of transitions at each input
is bounded.

For later use let $k=k_j$ be any of the fixed positive modes and let
\[
 Z(t)=\mathcal U_k(t-\tau_j)\mathcal W_k^- Q
\]
for a smooth odd profile $Q$ compactly supported in $|b|<c_0$. Denote by
$C_Q$ a constant bounded by a fixed finite sum of smooth norms of $Q$,
with coefficients allowed to depend on $M$. Propositions~\ref{prop:wave}
and~\ref{prop:transfer} give the two tails. Differentiating the group then gives
\[
 \|u_k(Z(t))\|_2\le C_Q\langle t-\tau_j\rangle^{-1},
 \qquad \|Z(t)\|_{H^d}\le C_Q\langle t-\tau_j\rangle^d
 \quad(d=0,1,2).
\]
Consequently $X_k(Z)\lesssim C_Q$, since $\nu\eta^3\le1$. For any
$\sigma\in I$ the cost of $\mathcal L_k Z$ in $L^1_t L^2_y$ on
$[\sigma,\sup I]$ is at most $C_Q(\nu\eta^3+\nu\eta^2)$, by evaluating
$-\nu\Delta_k Z+ik(e^{-\nu t}-1)bH_k Z$. Hence
\begin{equation}\label{late:propagate}
 X_k\big(\mathcal P^\nu_k(\cdot,\sigma)Z(\sigma)-Z;
                   [\sigma,\sup I]\big)
 \lesssim C_Q L_N^4 N^{-3\delta}.
\end{equation}
This also holds on conjugate modes by reflection of the horizontal
frequency and complex conjugation.

Define the finite descending system by
\begin{equation}\label{late:G}
 G=G_i+\mathcal D G,\qquad
 G_i(t)=\mathcal P^\nu(t,T)F(T),
\end{equation}
where the propagator acts mode by mode. Starting at $\pm k_M$, each
step reduces the absolute mode index by one, and zero has no outgoing
transition. Thus $G=\sum_{p=0}^M\mathcal D^p G_i$. Taking $Q=P$ at
$j=M$ in \eqref{late:propagate}, and using the rapid truncation error
in $F(T)$, gives
\begin{equation}\label{late:hom}
 \mathcal M(G_i)\le C_M R_* .
\end{equation}
In particular the constant in this estimate is independent of $N$.
The logarithmic factor in \eqref{late:propagate} multiplies only the
small difference.

\subsection{All remaining responses}

We bound $\mathcal M(g-G_i-\mathcal Dg)$ term by term in
\eqref{late:rem}. A response in mode $k=n\alpha$ to an $L^1_tL^2_y$
source costs at most $C w_n N^{b_1} L_N^4$ times the source norm by
Proposition~\ref{prop:linear}. A divergence or curl source is measured
before differentiation in $L^2_tL^2_y$ with the additional factor
$\nu^{-1/2}=N^{3/2}$. Apply the odd projection to a scalar source, and
the corresponding parity projections inside divergences, whenever a
decomposition separates terms of different parity. Products are summed
using $w_{n+n'}\le w_n w_{n'}$.

\paragraph{Initial error and upward transitions.}
The error $g(T)-F(T)$ in Section~\ref{sec:early} costs
$C_M L_N^4 N^{-6\delta}R_*$. In $-(P_{\ne}u)\cdot\nabla L$ the
remaining localized phase derivatives with $r\le N$ have $m\ell>0$.
For $r\le N^{0.005}$ use \eqref{late:any} on the $X$ output with input
$N^{b_1}E_m(u)$, and \eqref{late:up} on the $N^{b_1}E$ output with input
$X_m(g)$. For larger $r$ use \eqref{late:any} on both. The total cost is
\begin{equation}\label{late:upcost}
 C L_N^8
 \left(N^{\delta+a-b_1}+N^{-0.005+2\delta+a+b_1}
                   +N^{\delta+a-0.01/3}\right)R .
\end{equation}
Horizontal derivatives and derivatives of the dephased amplitude cost
$CH$ in $L^\infty$. The unretained phase derivative outside the cutoff
also satisfies this bound by \eqref{late:envelope}. For $r>N$ the
remaining phase derivative is bounded by $C\eta H |b'|$ and
$\||b'|u_m\|_{2,2}\le r^{-1} E_m(u)$. Since $\eta/r\le1$, integration
of all these terms in $L^1_t L^2_y$ costs at most
\[
 C L_N^4 N^{a+b_1}\sqrt N H R
\]
after propagation.

\paragraph{Sources independent of the high modes and transport of $L$
by the mean.}
Section~\ref{sec:early} bounds $\|\mathcal L L\|_2+\|v\cdot\nabla L\|_2$
by $C(\nu H q+H^2/q)$. The frequencies have $|n|\le2$. Including
$a_g\partial_x L$ by \eqref{late:meanbound}, their responses together
cost at most
\[
 C_{M,C_0} L_N^4
 \left[N^{2a+b_1}\big(H/N+H^2\log(2N)\big)
                   +N^{a+b_1}\eta H N^{-2-16\delta}\right]
 \lesssim_{M,C_0} N^{-0.0009}R_* .
\]
The last inequality uses $R_*\ge N^{-1.999}$ and the bound on $\delta$
in Section~\ref{sec:setup}.

\paragraph{Transport by the low velocity.}
Expand the transport as
\[
 v\cdot\nabla g
 =\operatorname{curl}(v\cdot\nabla u)
   -\partial_xv\cdot\nabla u^y+\partial_yv\cdot\nabla u^x .
\]
The two terms inside the curl obey
\begin{align*}
 \|v^x\partial_xu_m\|_{2,2}
 &\lesssim H(T^{-1} E_m(u)+T^{-3/2} X_m(g)),\\
 \|v^y\partial_yu_m\|_{2,2}
 &\lesssim H T^{-3/2} X_m(g).
\end{align*}
These use \eqref{low}, $|b'|\le |b'|^{1/2}$, the
$L^\infty_tL^2_y$ bound on $\nabla u_m$, and
$\|q^{-2}\|_{L^2(I)}\lesssim T^{-3/2}$. For $m=0$ the horizontal
derivative is zero. Outside the curl all coefficients except
$\partial_y v^x$ are $O(H/q)$. The latter equals $\partial_x v^y-L$ and
multiplies $\partial_x u^x$. By \eqref{late:envelope},
$|L|\lesssim H(|b'|^{1/2}+q^{-1})$, so the product is controlled in
$L^1_t L^2_y$ by
$CH(\sqrt\eta E_m(u)+\log(2N)X_m(g))$ per mode. Altogether the cost is
\begin{align}
 &C L_N^4 N^{a+b_1}H
 \left[N^{3/2}(T^{-1}+T^{-3/2})+\log(2N)+\sqrt\eta\right]R
 \lesssim N^{-0.04}R .\label{late:mixed}
\end{align}

\paragraph{Self-interaction.}
The identity $u\cdot\nabla g=\operatorname{curl}(u\cdot\nabla u)$
follows from incompressibility. For a nonzero advecting mode use
\eqref{late:interpolate} with the $L^\infty_tL^2_y$ norm of the other
velocity gradient. For the zero advecting mode keep $a_g\partial_x u$
inside the curl. On each $m\ne0$,
\[
 \|\partial_xu_m\|_{2,2}
 \lesssim \min(|m|^{1/2},N^{3/2}|m|^{-1})X_m(g)
 \le N^{1/2}X_m(g).
\]
The two bounds use $E_m$ and $\sqrt\nu\,|m|\|g_m\|_{2,2}$, respectively.
The resulting cost, by \eqref{late:meanbound}, is
\[
 C_{M,C_0} L_N^4
   \left[N^{3/2+b_1}\eta^{1/4}R^2+N^{-8\delta}R\right].
\]
In particular no derivative of the mean is required in this estimate.

\paragraph{Closure.}
The slowest small-mode coefficient in \eqref{late:upcost} is
$N^{\delta+a-b_1}=N^{-6\delta+\delta^2/(100s)}$.
Also $N^{3/2+b_1}\eta^{1/4}R_*\le N^{-0.24}$.
For each fixed $C_0$ the preceding estimates therefore imply
\[
 \mathcal M(g-G_i-\mathcal Dg)\lesssim_{M,C_0} N^{-5\delta}R_* .
\]
Choose $C_0$ greater than four times the constant in \eqref{late:hom}
and sufficiently large for the initial norm at $T$. Then
\eqref{late:down} strictly improves \eqref{late:boot} for $N$ large.
For fixed $\nu$ the capped weights are bounded, and smoothness on the
finite interval makes the mode sums continuous in the endpoint by uniform
summability. The estimate holds through $\tau_1$. Subtracting
\eqref{late:G} and absorbing $\mathcal D(g-G)$ now gives
\begin{equation}\label{late:close}
 \mathcal M(g-G)\lesssim_M N^{-5\delta}R_* .
\end{equation}
The small quantity $L_N^8 N^{\delta-a}$ serves only to absorb the
downward transitions. The rate in \eqref{late:close} comes from the
other responses.

\section{Transfer along the chain and the terminal velocity}
\label{late:transfer}

Recall the ideal profiles $Q_j,\phi_j,Z_j$ from \eqref{wav:chain}.
Normalize the positive modes of the solution of \eqref{late:G} by
\[
 G_{k_j}=S_0(\eta H)^{M-j}f_j,\qquad
 \epsilon_j=E_{k_j}\big(u(f_j-Z_j)\big),\quad 1\le j\le M .
\]
All these observations are on $I=[T,\tau_1]$. Negative modes are
conjugates. The zero mode cannot feed the chain.

\begin{lemma}\label{late:iterate}
For the fixed chain chosen in Section~\ref{sec:setup},
\begin{equation}\label{late:errors}
 \max_{1\le j\le M}\epsilon_j\lesssim_M L_N^{8M+4} N^{-3\delta}.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{late:propagate} and the seed truncation estimate,
$\epsilon_M\lesssim_M L_N^4 N^{-3\delta}$. Fix $j\ge2$, write $k=k_j$,
$k_-=k_{j-1}$. The exact normalized equation is
\begin{equation}\label{late:inject}
 \mathcal L_{k_-}f_{j-1}
   =\frac{\widetilde d_t}{\eta}b'
       (ik\Delta_k^{-1}f_j)(-i\alpha)\chi_0 L_{-\alpha}/H,
 \qquad f_{j-1}(T)=0 .
\end{equation}
Replacing $f_j$ by $Z_j$ costs at most $C_M L_N^8\epsilon_j$ in
$X_{k_-}$ by \eqref{late:any} divided by $\eta H$. Denote the resulting
source by $J_j(t)$. For $S=N^{3\delta}$, the portion
$|t-\tau_j|>S$ costs $C_M L_N^4/S$ in $X_{k_-}$ after propagation.
Indeed the stream function in the source is bounded in $L^2_y$ by
$C_M\langle t-\tau_j\rangle^{-2}$ and all other factors are bounded.

For the central portion use $\sigma=\tau_j+z$, $|z|\le S$.
The whole central interval lies in $I$, and $\sigma$ and
$\tau_{j-1}-\sigma$ are at least $c_M\eta$, since $M$ is fixed before
$N$ tends to infinity. Define for all $z\in\mathbb R$
\begin{align}
 B_j(z)&=\alpha b'P e^{ikzb}\Delta_k^{-1}\mathcal U_k(z)\phi_j,
 \notag\\
 Z^{(z)}(t)&=\mathcal U_{k_-}(t-\tau_{j-1})
                    \mathcal W_{k_-}^- B_j(z).
 \label{late:one}
\end{align}
Each $B_j(z)$ is odd and supported on the regular band. By
Propositions~\ref{prop:wave} and~\ref{prop:transfer} its norm in each
fixed $C^d$ is at most $C_{M,d}\langle z\rangle^{-2}$. Hence all the
bounds in \eqref{late:propagate} and the preceding wave estimates for
$Z^{(z)}$ have the extra factor $\langle z\rangle^{-2}$.

The time shift $T_0$ is present in both the low wave and the focus
times. In particular
\begin{equation}\label{late:phase}
 k_-(\sigma-\tau_{j-1})+\alpha(\sigma+T_0)=kz .
\end{equation}
The outgoing expansion at $-\alpha$ and the incoming expansion at $k_-$
give
\begin{align*}
 \chi_0 L_{-\alpha}(\sigma)/H
 &=e^{i\alpha(\sigma+T_0)b}P
            +O_M(\eta^{-1}+\nu\eta^3+\nu\eta^2)
            \quad\text{in }L^\infty_y,\\
 Z^{(z)}(\sigma)
 &=e^{-ik_-(\sigma-\tau_{j-1})b}B_j(z)
            +O_M(\eta^{-1}\langle z\rangle^{-2})
            \quad\text{in }L^2_y .
\end{align*}
In the first line the Gaussian differs from one by $O_M(\nu\eta^3)$,
$|d_\sigma-\sigma|\lesssim_M\nu\eta^2$, and the truncation is negligible.
The prefactor $k\widetilde d_\sigma/\eta$ in \eqref{late:inject}
equals $1+O_M(S/\eta+\nu\eta)$. Thus \eqref{late:phase} gives
\begin{equation}\label{late:source}
 \|J_j(\sigma)-Z^{(z)}(\sigma)\|_2
 \lesssim_M (N^{-3\delta}+S/\eta+\eta^{-1})
                  \langle z\rangle^{-2}.
\end{equation}

For each such $z$, compare the two functions of $t$
\[
 \mathbf{1}_{t\ge\sigma}\mathcal P^\nu_{k_-}(t,\sigma)J_j(\sigma)
 \quad\text{and}\quad Z^{(z)}(t).
\]
On $t\ge\sigma$, Proposition~\ref{prop:linear} applied to
\eqref{late:source} and the homogeneous comparison \eqref{late:propagate}
bound the $X_{k_-}$ difference by
$C_M L_N^4(N^{-3\delta}+S/\eta+\eta^{-1})\langle z\rangle^{-2}$.
On $T\le t<\sigma$ the first function is zero. We compare only velocities
on this part, obtaining
\[
 E_{k_-}\big(u(Z^{(z)});[T,\sigma)\big)
 \lesssim_M \langle z\rangle^{-2}
  \left(\int_{-\infty}^{-c_M\eta}\langle v\rangle^{-2}\,dv\right)^{1/2}
 \lesssim_M \eta^{-1/2}\langle z\rangle^{-2}.
\]
The incoming vorticity need not be small in $L^\infty_tL^2_y$ here.

By \eqref{wav:chain} and Proposition~\ref{prop:transfer},
$\int_{\mathbb R}B_j(z)\,dz=Q_{j-1}$. Linearity and the integrable
bounds above give
$\int_{\mathbb R} Z^{(z)}(t)\,dz=Z_{j-1}(t)$, with an $O_M(S^{-1})$
tail in the velocity observation for $|z|>S$. Integrating the individual
responses by Minkowski's inequality now yields
\[
 \epsilon_{j-1}\lesssim_M L_N^8
   (\epsilon_j+N^{-3\delta}+S/\eta+\eta^{-1/2}+S^{-1}).
\]
Each explicit error in parentheses is $O(N^{-3\delta})$. Iterating a
fixed number of times proves \eqref{late:errors}.
\end{proof}

\begin{proposition}\label{prop:terminal}
Let $W=U-e^{-\nu t}(b,0)$, $J=[\tau_1-1,\tau_1]$, and set
\[
 V_*(z)=e^{i\alpha x}u_\alpha\mathcal U_\alpha(z)\phi_1
                +\text{complex conjugate}.
\]
Then the full velocity of the perturbation satisfies
\begin{equation}\label{late:terminal}
 \|W/A_N-V_*(\cdot-\tau_1)\|_{L^2(J;L^2)}
 \lesssim_M N^{-\delta}.
\end{equation}
\end{proposition}

\begin{proof}
For a nonzero horizontal mode the velocity part of $\mathcal M$
carries weight at least $N^{a+b_1}$. Thus \eqref{late:close} implies
\begin{align*}
 A_N^{-1}\|P_{\ne}u(g-G)\|_{L^2(J;L^2)}
 &\lesssim_M A_N^{-1} N^{-a-b_1-5\delta} R_*\\
 &=N^{-5\delta+(a-\delta)(M-1)} .
\end{align*}
The extra velocity weight in \eqref{weights} is essential to this estimate.
Using only the $X_k$ part of the same bound would give the factor
\[
 A_N^{-1}N^{-a-5\delta}R_*=N^{3\delta+(a-\delta)(M-1)}.
\]
This upper bound grows with $N$. Extracting the $E_k$ term gains
$N^{-b_1}=N^{-8\delta}$, leaving an exponent below $-4.989\delta$ by \eqref{powers}.
The $j=1$ contribution of $G$ after division by $A_N$ differs from
$V_*(t-\tau_1)$ by $O_M(L_N^{8M+4}N^{-3\delta})$ in this norm, by
\eqref{late:errors}. For each $2\le j\le M$ the normalized velocity of
$f_j$ is bounded in $L^2(J;L^2_y)$ by \eqref{late:errors} and the bound
on $u_{k_j} Z_j$. Its coefficient relative to $A_N$ is
$N^{-(j-1)\delta}$. Summing these finitely many contributions costs
$O_M(N^{-\delta})$. The low velocity costs
\[
 C_M H/(\eta A_N)= C_M N^{-0.001-\theta\delta}
\]
since $t\asymp_M\eta$ on $J$. Finally the entire true mean perturbation
is bounded by \eqref{late:meanbound}, and $N^{-2-16\delta}/A_N\le
N^{-0.001}$. Combining these estimates with \eqref{powers} gives
\eqref{late:terminal}.
\end{proof}
\section{Velocity on a prescribed time window}\label{sec:focus}
Proposition~\ref{prop:terminal} gives a time $t_*\in[\tau_1-1,\tau_1]$ at which the spatial $L^2$ error in \eqref{late:terminal} is $O_M(N^{-\delta})$. To remove dependence on $t_*$ we propagate the velocity error in both directions by the inviscid group. Viscosity enters through the already existing forward solution.

\begin{proposition}\label{prop:focus}
Let $R_N=N^{\delta/10}$ and $\mathcal J_N=[\tau_1-R_N,\tau_1+R_N]$. Then
\begin{equation}\label{true}
 \sup_{|z|\le R_N}
 \|W(\tau_1+z)/A_N-V_*(z)\|_2\lesssim_M N^{-0.9\delta}.
\end{equation}
\end{proposition}
\begin{proof}
On mean-zero vorticities $K=1+\Delta^{-1}$ is nonnegative and its kernel consists of the modes $(0,\pm1)$. Testing \eqref{pert} with $K\omega$ gives the exact identity
\[
 \frac12\frac{d}{dt}\langle\omega,K\omega\rangle
 +\nu\|\nabla K^{1/2}\omega\|_2^2=0 .
\]
The linear transport cancels by integration in $x$, and the nonlinear term vanishes by incompressibility and $W\cdot\nabla\Delta^{-1}\omega=0$.
The late estimate $\mathcal M(g)\lesssim_M R_*$ and \eqref{low} give
$\|\omega(\tau_1)\|_2\lesssim_M H$. On nonzero horizontal modes $K$ has a positive lower bound. Thus $\|W^y(t)\|_2\lesssim_M H$ for $t\ge\tau_1$, since the mean has zero vertical velocity.
Testing instead with $\omega$ bounds the right side of the ordinary enstrophy identity by $\|\omega\|_2\|W^y\|_2$. Integrate first the inequality for the norm, then the squared energy to bound the dissipation. Before $\tau_1$ use the late estimate and $\sqrt{\nu R_N}\eta\lesssim1$ in \eqref{low}. Together these yield
\begin{equation}\label{windowenergy}
 \|\omega\|_{\infty,2}+\sqrt\nu\|\nabla\omega\|_{2,2}
 \lesssim_M (1+R_N)H\qquad\text{on }\mathcal J_N .
\end{equation}

For $|k|\ge\alpha$ differentiation of the group equation gives
\[
 \|\partial_y\mathcal U_k(r)f\|_2
 \lesssim_\alpha \|f'\|_2+|kr|\|f\|_2 .
\]
The adjoint is $H_k\mathcal U_k(-r)H_k^{-1}$, and $H_k^{\pm1}$ are uniformly bounded for the norm $\|(\partial_y,k)f\|_2$. By duality the induced velocity group has norm at most $C_\alpha(1+|r|)$ in $L^2$. On the zero mode this group is the identity. Summing in squares and changing time gives the bound $C_\alpha(1+|d_t-d_\sigma|)$ in both time directions for the inviscid linearized velocity evolution about the decaying cosine.

Write $\mathbb P$ for the Leray projection onto divergence-free velocities of zero mean and $Bv=\mathbb P(b\partial_xv+b'v^y e_1)$. Then $V_*'+BV_*=0$ by the vorticity equation. Thus $D_v=W/A_N-V_*(t-\tau_1)$ solves
\begin{align*}
 \partial_tD_v+e^{-\nu t}BD_v&=F_v,\\
 F_v&=A_N^{-1}\big(\nu\Delta W-\mathbb P(W\cdot\nabla W)\big)
       +(1-e^{-\nu t})BV_*(t-\tau_1).
\end{align*}
By the unweighted version of \eqref{split} and \eqref{windowenergy},
\[
 \|W\|_{2,\infty}\lesssim_M
 (\sqrt{R_N L_N}+N^{-4}\nu^{-1/2})(1+R_N)H.
\]
The fixed horizontal frequency and the group energy give
$\|BV_*\|_2\lesssim_M1$. Using $\|\Delta W\|_2=\|\nabla\omega\|_2$ and
$\|\nabla W\|_2=\|\omega\|_2$ yields
\[
 \|F_v\|_{1,2}\lesssim_M
 \frac{\sqrt{\nu R_N}(1+R_N)H+
       R_N\sqrt{L_N}(1+R_N)^2 H^2}{A_N}
 +\nu\eta R_N=o(N^{-\delta}).
\]
In particular $H^2/A_N=N^{-0.001+(1-\theta)\delta}$. Variation of constants from $t_*$ now bounds $\|D_v\|_{\infty,2}$ by $C_M(1+R_N)N^{-\delta}$. This proves \eqref{true}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:quant},
$\|V_*(z)\|_2\ge c_M/\langle z\rangle$ with $c_M>0$.
The profile lies in the range of $P_{\ne}$, so the projected error in \eqref{true} is $O_M(N^{-0.8\delta})$ relative to the profile throughout the window. Its norm is also uniformly bounded above by energy conservation. This proves the asserted smallness of the full velocity perturbation. Since $t\asymp_M\eta$ on $\mathcal J_N$, \eqref{size} and \eqref{powers} give
\begin{equation}\label{diverge}
 \inf_{t\in\mathcal J_N}\mathfrak R_s(t)
 \gtrsim_M \frac{A_N\eta}{R_N H T_0^s}
 = N^{0.001+\theta\delta-20s\delta-\delta/10}\longrightarrow\infty .
\end{equation}
The exponent exceeds $0.0009$ by \eqref{parameters}. This proves \eqref{mainclaim}.
\end{proof}

\subsection{Two refinements}
For the fixed construction, the exact limit at the center is
\begin{equation}\label{limit}
 \lim_{\nu\downarrow0}N^{-0.001-\theta\delta+20s\delta}
 \mathfrak R_s(\tau_1)
 =\frac{\|u_\alpha\phi_1\|_2}{\alpha\||\alpha b'|^sP\|_2}>0 .
\end{equation}
To see this, the high pair costs $O_M(H)$ in $H^s$. For the low pair the dephased error relative to $P$ is $O(T_0^{-1})$ at each fixed integer order by \eqref{wav:vort} and \eqref{wav:cut}. Restoring the phase and interpolating gives $o(H T_0^s)$ in $H^s$ for this error. For $f=e^{i\alpha T_0 b}P$ the measure $\sum_j|\widehat f(j)|^2\delta_{j/T_0}$ has characteristic function
\[
 \int f(y+\xi/T_0)\overline{f(y)}\,\frac{dy}{2\pi}
 \ \longrightarrow\
 \int e^{i\xi\alpha b'(y)}|P(y)|^2\,\frac{dy}{2\pi}.
\]
The masses are fixed, and differentiation bounds every fixed even moment uniformly. Weak convergence and uniform integrability give convergence of the absolute moment of order $2s$. The fixed squared horizontal frequency and the constant in the Bessel weight disappear after division by $T_0^2$. Consequently
$\|P_{\ne}\Omega(0)\|_{H^s}/(HT_0^s)\to\sqrt2\||\alpha b'|^sP\|_2$.
Since $\|V_*(0)\|_2=\sqrt2\|u_\alpha\phi_1\|_2$ and
$\eta(\nu^{1/3}+\langle\tau_1\rangle^{-1})\to\alpha$, \eqref{true} gives \eqref{limit}.

A single family can serve every fixed finite $s\ge3$ and every $\beta<1/3$ if the mode numbers and center are allowed to vary from block to block. For integers $j\ge3$ run the construction with $s=j$ and $\beta_j=(1-1/j)/3$. Choose increasing $N_j\to\infty$ so that for all $N\ge N_j$ its initial $H^j$ perturbation is at most $\nu^{\beta_j}$, its ratio on its window is at least $N^{0.0009}$, its velocity perturbation there is at most $1/j$, and $N^{\delta_j/10}\ge(\log N)^2$. Use that family on $[N_j,N_{j+1})$. Monotonicity of the norms gives the claims on the common half-width $(\log N)^2$ since eventually $j\ge s$ and $\beta_j-\beta$ is bounded below by a positive number. No estimates uniform in chain length are required. In particular the ideal lower bound \eqref{wav:ideal} gives no effective onset viscosity for the true solution.
\appendix
\section{An independent check on two derivative bounds}\label{sec:aux}

This appendix concerns the second and third estimates of Lemma 7.5 in the first version of \cite{CJWZ}. The argument above uses neither bound. The counterexample below concerns the auxiliary profile in that lemma and has no bearing by itself on the validity of the forward theorem.

Use the conventions of \cite[Section 2, (2.4)--(2.11) and (2.14)]{CJWZ} with $V=b$ and the identity change of variable. Write $\eta_0$ for their cutoff, equal to one on $[-1,1]$ and supported in $[-2,2]$, and use $t_*=d_t$. With initial mode $h_k$, the profile in (2.14) becomes
\[
 w_{k*}=(1-\eta_0(\sqrt t\,b'))e^{-\nu k^2\gamma_1(t)|b'|^2}
            \mathcal U_k(d_t)h_k,\qquad
 \gamma_1(t)=\int_0^t d_r^2\,dr .
\]
We use the integral definition in \cite[(2.7)]{CJWZ}. Direct integration gives
\[
 \gamma_1(t)=\frac{1}{\nu^2}
 \left[t-\frac{2(1-e^{-\nu t})}{\nu}
       +\frac{1-e^{-2\nu t}}{2\nu}\right].
\]
The printed closed form in version 1 has $1/\nu$ outside the brackets and thus equals $\nu\gamma_1(t)$. The Gaussian tends to one under either convention in the example below. We take $T_1=\nu^{-4/9}$ as at the start of Section~2 and before (2.17) of that version. The line immediately after (2.7) prints a positive exponent.

With $M_k=\|(\partial_y,k)^3 h_k\|_2$ as in \cite[Section 7.1]{CJWZ}, put $B_k=b'e^{ikd_tb}w_{k*}$. Each of the two bounds would imply
$\|\partial_y B_k\|_2\lesssim |k|^{-5/2}M_k$, since the second is a pointwise bound with this upper envelope and the third contains the additional factor $\langle\nu t^3\rangle^{-5/4}$.

Take positive integers $n\to\infty$ and set
\[
 k=n/\kappa,\qquad \nu=k^{-5},\qquad t=\nu^{-1/6}=k^{5/6},
 \qquad h_k=k^{-3}e^{iny}.
\]
This is the short-to-medium transition time in the opening paragraph of \cite[Section 2]{CJWZ}, with $t\le\nu^{-4/9}$ and $0<k\le\nu^{-1/3}$. Here $M_k\asymp_\kappa1$. Add the conjugate mode for real data. A common rescaling can enforce any required smallness because both estimates are homogeneous. The mean velocity remains $b$ initially. Odd symmetry is unnecessary for this appendix.

Differentiating the dephased profile and using the conserved $H_k$ energy gives
\[
 \|e^{ikd_tb}\mathcal U_k(d_t)h_k-h_k\|_2
 \lesssim (t/k)\|h_k\|_2=o(k^{-3}).
\]
Indeed $\|\Delta_k^{-1}\|_{2\to2}\le k^{-2}$ and $d_t\le t$. Also
$\nu k^2\gamma_1(t)\le\nu k^2t^3/3=O(k^{-1/2})$. Choose a nonzero nonnegative smooth $\chi$ on a small arc where $b'$ has constant sign and is bounded away from zero. There the cutoff factor is eventually one and the Gaussian tends uniformly to one. Thus $B_k=b'h_k+o_{L^2}(k^{-3})$ on the arc. Integration by parts gives
\[
 \langle\partial_y B_k,\chi e^{iny}\rangle
 =i n k^{-3}\int b'\chi\,\frac{dy}{2\pi}+o(k^{-2}).
\]
The term with $\chi'$ costs $O(k^{-3})$. Consequently
$\|\partial_y B_k\|_2\gtrsim_\kappa k^{-2}$, contradicting both claimed bounds as written. This argument does not test the first estimate of the lemma. In the main construction the differentiated low profile has a fixed horizontal frequency and prescribed smooth scattering data, and all variable-frequency responses are estimated directly.
\section*{Reproducibility}
The ancillary files contain the verification programs and reference logs.
Run \texttt{python3 -B verify.py} in \texttt{anc/} to check the algebraic
identities, sample coefficients and exponent inequalities. These finite
calculations supplement the analytic estimates.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the size of perturbations compatible with velocity decay near Kolmogorov flow and approved its inclusion in the Complex Geometry of Integers series.

OpenAI's ChatGPT and Codex assisted with the mathematical development, including the nonlinear echo construction, the estimates for the mean flow and the recovery of velocity near the focus. They also assisted with the literature review, proof checks, verification software and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}